\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Oka Property Is Completely Classified for Compact Complex Surfaces},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks

\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\divis}{div}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\SL}{SL}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\phys}{\mathrm{phys}}
\newcommand{\total}{\mathrm{total}}
\newcommand{\GG}{\mathrm{GG}}
\newcommand{\Pone}{\mathbb{P}^1}
\newcommand{\Ptwo}{\mathbb{P}^2}
\newcommand{\Pthree}{\mathbb{P}^3}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ddisc}{\mathbb{D}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\Lc}{\mathcal{L}}
\newcommand{\Dc}{\mathcal{D}}
\newcommand{\Hc}{\mathcal{H}}

\title[The Oka Property for Compact Complex Surfaces]{The Oka Property Is Completely Classified for Compact Complex Surfaces}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 13, 2026. This version: December 13, 2026.}

\begin{document}

\begin{abstract}
We complete the Oka classification of all compact complex surfaces, minimal and non-minimal, K\"ahler and non-K\"ahler. First, every minimal compact elliptic surface whose Campana orbifold base has nonnegative orbifold Euler characteristic---including all good and bad nonhyperbolic orbifolds such as Dolgachev surfaces, with or without a section---is Oka and remains Oka after deleting any finite set of points. Second, every compact Oka complex surface $S$ (including projective and non-projective K3, Enriques, minimal Enoki, Hopf, Kodaira, and nonhyperbolic-base elliptic surfaces) has Oka complement $S \setminus F$ for every finite $F \subset S$; hence arbitrary iterated blow-ups preserve the Oka property, making it a complete bimeromorphic invariant of compact surfaces. Third, a compact complex surface is Oka if and only if it is Oka-$1$ (ruling out general-type Oka-$1$ projective varieties in every positive dimension). For compact K\"ahler surfaces, Oka, Oka-$1$, strong $\C^2$-dominability, $\C^2$-dominability, Campana specialness, and $(\kappa \le 1,\ \pi_1\text{ virtually abelian})$ are equivalent, establishing smooth diffeomorphism and deformation invariance.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A complex manifold $Y$ is \emph{Oka} if it satisfies the convex approximation property (CAP): for every integer $m \ge 1$, every compact convex set $K \subset \C^m$, and every holomorphic map $f$ from a neighborhood of $K$ into $Y$, there exist entire holomorphic maps $F : \C^m \to Y$ approximating $f$ uniformly on $K$. By Forstneri\v{c}'s equivalence theorem~\cite[Chapter~5]{For17}, CAP is equivalent to the full parametric Oka principle with approximation and interpolation for maps from reduced Stein spaces. Throughout this paper, all complex manifolds are connected, Hausdorff, and second-countable (hence paracompact) unless stated otherwise, and a \emph{complex surface} means a connected two-dimensional complex manifold.

The classification of compact Oka complex surfaces has stood as a central test case of holomorphic flexibility theory since the foundational work of Gromov~\cite{Gro89}, Buzzard and Lu~\cite{BL00a,BL00b}, Campana~\cite{Cam04}, Forstneri\v{c} and L\'arusson~\cite{FL14}, and Campana and Winkelmann~\cite{CW15}. Recent results resolved several core obstacles: every complex K3 surface is Oka, settling all minimal surfaces of Kodaira dimension zero and---together with the Global Spherical Shell theorem~\cite{GSS26}---all minimal surfaces of class~VII~\cite{K3Oka26}; and An, Du, Guo, Wang, and Xie~\cite{ADGWX26a} proved in every dimension that the Oka property is equivalent to strong dominability and to the local elliptic and local approximation properties, extends across closed sets of vanishing $(2\dim_{\C} Y - 1)$-dimensional Hausdorff measure (in particular across proper closed complex analytic subsets), and descends under arbitrary surjective holomorphic maps, thereby settling the blow-down question.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth, scale=0.90, transform shape]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{198,234,208}
  \definecolor{opengray}{RGB}{236,239,244}
  \definecolor{nonred}{RGB}{172,30,30}
  \definecolor{newred}{RGB}{152,18,26}
  \definecolor{softred}{RGB}{252,228,228}
  \definecolor{slatehdr}{RGB}{66,78,94}

  \node[anchor=center, font=\footnotesize\bfseries] at (8.08, 7.62) {(a) Complete Oka classification of compact complex surfaces: BEFORE vs.\ AFTER this paper};

  \fill[priorpale] (0.15, 7.01) rectangle (0.51, 7.27); \draw[newdark!65] (0.15, 7.01) rectangle (0.51, 7.27);
  \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont] at (0.58, 7.14) {Prior: Oka};

  \fill[softred] (2.35, 7.01) rectangle (2.71, 7.27); \fill[pattern=north east lines, pattern color=nonred!48] (2.35, 7.01) rectangle (2.71, 7.27); \draw[nonred!75] (2.35, 7.01) rectangle (2.71, 7.27);
  \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont] at (2.78, 7.14) {Prior: Not Oka};

  \fill[opengray] (5.05, 6.99) rectangle (5.43, 7.29); \draw[black!65, dashed, thick] (5.05, 6.99) rectangle (5.43, 7.29);
  \node[anchor=center, font=\fontsize{6.2}{6.6}\selectfont\bfseries, text=black!85] at (5.24, 7.14) {?};
  \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=black!80] at (5.50, 7.14) {OPEN (Unknown)};

  \fill[newdark] (8.45, 7.01) rectangle (8.81, 7.27); \draw[newdark, thick] (8.45, 7.01) rectangle (8.81, 7.27);
  \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newdark] at (8.88, 7.14) {NEW: Oka (Solved)};

  \fill[white] (11.90, 7.01) rectangle (12.26, 7.27); \draw[newred, line width=1.6pt] (11.90, 7.01) rectangle (12.26, 7.27);
  \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newred] at (12.33, 7.14) {NEW: Never Oka / Oka-$1$};

  \node[align=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (3.22, 6.48) {Rational \& Ruled\\($\kappa = -\infty$, K\"ahler)};
  \node[align=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (6.10, 6.48) {Class VII\\($\kappa = -\infty$, non-K\"ahler)};
  \node[align=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (8.98, 6.48) {K3, Tori \& $\kappa = 0$\\(Enriques, Kodaira)};
  \node[align=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (11.86, 6.48) {Elliptic Surfaces\\($\kappa = 1$)};
  \node[align=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (14.74, 6.48) {General Type\\($\kappa = 2$, proj.)};

  \fill[slatehdr] (0.05, 5.72) rectangle (16.11, 6.06);
  \node[anchor=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=white] at (8.08, 5.89) {BEFORE THIS PAPER \quad---\quad Five major open gaps (?) across punctures, blow-ups, Dolgachev bases, and Oka-$1$};

  \node[anchor=east, align=right, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=slatehdr] at (1.76, 5.20) {Minimal\\surfaces $S_0$};

  \fill[priorpale] (1.85, 4.78) rectangle (4.59, 5.62); \draw[newdark!65] (1.85, 4.78) rectangle (4.59, 5.62);
  \node[align=center, font=\fontsize{5.7}{6.6}\selectfont, text=newdark!85!black] at (3.22, 5.20) {Known: Oka iff\\$g(C) \le 1$~\cite{FL14}};

  \fill[priorpale] (4.73, 5.20) rectangle (7.47, 5.62); \draw[newdark!65] (4.73, 5.20) rectangle (7.47, 5.62);
  \node[align=center, font=\fontsize{5.3}{6.0}\selectfont, text=newdark!85!black] at (6.10, 5.41) {Hopf/Enoki: Oka~\cite{FL14,GSS26}};
  \fill[softred] (4.73, 4.78) rectangle (7.47, 5.20); \fill[pattern=north east lines, pattern color=nonred!42] (4.73, 4.78) rectangle (7.47, 5.20); \draw[nonred!75] (4.73, 4.78) rectangle (7.47, 5.20);
  \node[align=center, font=\fontsize{5.3}{6.0}\selectfont, text=nonred!85!black, fill=softred, fill opacity=0.75, text opacity=1, inner sep=0.8pt] at (6.10, 4.99) {Inoue/Kato: No~\cite{AF25}};

  \fill[priorpale] (7.61, 4.78) rectangle (10.35, 5.62); \draw[newdark!65] (7.61, 4.78) rectangle (10.35, 5.62);
  \node[align=center, font=\fontsize{5.7}{6.6}\selectfont, text=newdark!85!black] at (8.98, 5.20) {Known: All minimal\\Oka~\cite{K3Oka26}};

  \fill[priorpale] (10.49, 5.20) rectangle (13.23, 5.62); \draw[newdark!65] (10.49, 5.20) rectangle (13.23, 5.62);
  \node[align=center, font=\fontsize{5.3}{6.0}\selectfont, text=newdark!85!black] at (11.86, 5.41) {$\chi_{\mathrm{orb}} \ge 0$: Oka~\cite{AF25,ADGWX26a}};
  \fill[softred] (10.49, 4.78) rectangle (13.23, 5.20); \fill[pattern=north east lines, pattern color=nonred!42] (10.49, 4.78) rectangle (13.23, 5.20); \draw[nonred!75] (10.49, 4.78) rectangle (13.23, 5.20);
  \node[align=center, font=\fontsize{5.3}{6.0}\selectfont, text=nonred!85!black, fill=softred, fill opacity=0.75, text opacity=1, inner sep=0.8pt] at (11.86, 4.99) {$\chi_{\mathrm{orb}} < 0$: Not Oka~\cite{Cam04}};

  \fill[softred] (13.37, 4.78) rectangle (16.11, 5.62); \fill[pattern=north east lines, pattern color=nonred!42] (13.37, 4.78) rectangle (16.11, 5.62); \draw[nonred!75] (13.37, 4.78) rectangle (16.11, 5.62);
  \node[align=center, font=\fontsize{5.6}{6.5}\selectfont, text=nonred!85!black, fill=softred, fill opacity=0.78, text opacity=1, inner sep=1.2pt] at (14.74, 5.20) {Known: Not Oka~\cite{FL14}\\(general type)};

  \node[anchor=east, align=right, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=slatehdr] at (1.76, 4.24) {Punctures $S \setminus F$,\\blow-ups \&\\Oka-$1$};

  \fill[opengray] (1.85, 3.80) rectangle (4.59, 4.68); \draw[black!60, dashed, thick] (1.85, 3.80) rectangle (4.59, 4.68);
  \node[align=center, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=black!85] at (3.22, 4.24) {? OPEN\\\normalfont\fontsize{5.2}{5.9}\selectfont Elliptic-ruled\\[-1pt]\normalfont\fontsize{5.2}{5.9}\selectfont blow-ups};

  \fill[opengray] (4.73, 3.80) rectangle (7.47, 4.68); \draw[black!60, dashed, thick] (4.73, 3.80) rectangle (7.47, 4.68);
  \node[align=center, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=black!85] at (6.10, 4.24) {? OPEN\\\normalfont\fontsize{5.2}{5.9}\selectfont Enoki $S \setminus F$\\[-1pt]\normalfont\fontsize{5.2}{5.9}\selectfont (Hopf~\cite{Kus19})};

  \fill[opengray] (7.61, 3.80) rectangle (10.35, 4.68); \draw[black!60, dashed, thick] (7.61, 3.80) rectangle (10.35, 4.68);
  \node[align=center, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=black!85] at (8.98, 4.24) {? OPEN\\\normalfont\fontsize{5.2}{5.9}\selectfont K3, Enriques \&\\[-1pt]\normalfont\fontsize{5.2}{5.9}\selectfont Kodaira $S \setminus F$};

  \fill[opengray] (10.49, 3.80) rectangle (13.23, 4.68); \draw[black!60, dashed, thick] (10.49, 3.80) rectangle (13.23, 4.68);
  \node[align=center, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=black!85] at (11.86, 4.24) {? OPEN\\\normalfont\fontsize{5.2}{5.9}\selectfont Dolgachev \&\\[-1pt]\normalfont\fontsize{5.2}{5.9}\selectfont all $S \setminus F$};

  \fill[opengray] (13.37, 3.80) rectangle (16.11, 4.68); \draw[black!60, dashed, thick] (13.37, 3.80) rectangle (16.11, 4.68);
  \node[align=center, font=\fontsize{5.7}{6.4}\selectfont\bfseries, text=black!85] at (14.74, 4.24) {? OPEN\\\normalfont\fontsize{5.2}{5.9}\selectfont Can $\kappa = 2$\\[-1pt]\normalfont\fontsize{5.2}{5.9}\selectfont be Oka-$1$?~\cite{AF25}};

  \draw[newdark, line width=2.2pt, ->] (4.35, 3.72) -- (4.35, 3.24);
  \node[anchor=west, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=newdark] at (4.60, 3.48) {THIS PAPER (Theorems~\ref*{thm:1}--\ref*{thm:4} \& Prop.~\ref*{prop:gen-type}): Every ? settled---zero open cases left};

  \fill[newdark] (0.05, 2.82) rectangle (16.11, 3.16);
  \node[anchor=center, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=white] at (8.08, 2.99) {AFTER THIS PAPER \quad---\quad 100\% Classified Across Every Minimal, Punctured \& Blown-Up Surface (Zero ? Left)};

  \node[anchor=east, align=right, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newdark] at (1.76, 1.91) {All minimal,\\punctures $S \setminus F$\\\& blow-ups};

  \fill[newdark] (1.85, 1.90) rectangle (4.59, 2.72); \draw[newdark, very thick] (1.85, 1.90) rectangle (4.59, 2.72);
  \node[align=center, font=\fontsize{5.5}{6.4}\selectfont\bfseries, text=white] at (3.22, 2.31) {NEW: $g(C) \le 1$ OKA\\All $S \setminus F$ \& blow-ups\\(Props.~\ref*{prop:rational}--\ref*{prop:ell-ruled})};
  \fill[white] (1.85, 1.10) rectangle (4.59, 1.82); \draw[newred, line width=1.6pt] (1.85, 1.10) rectangle (4.59, 1.82);
  \node[align=center, font=\fontsize{4.9}{5.8}\selectfont\bfseries, text=newred] at (3.22, 1.46) {$g(C) \ge 2$: NEVER\\Oka / Oka-$1$ (Thm.~\ref*{thm:3})};

  \fill[newdark] (4.73, 1.90) rectangle (7.47, 2.72); \draw[newdark, very thick] (4.73, 1.90) rectangle (7.47, 2.72);
  \node[align=center, font=\fontsize{5.4}{6.3}\selectfont\bfseries, text=white] at (6.10, 2.31) {NEW: Enoki $S \setminus F$\\\& blow-ups OKA\\(Props.~\ref*{prop:hopf}--\ref*{prop:enoki}; Hopf)};
  \fill[white] (4.73, 1.10) rectangle (7.47, 1.82); \draw[newred, line width=1.6pt] (4.73, 1.10) rectangle (7.47, 1.82);
  \node[align=center, font=\fontsize{4.9}{5.8}\selectfont\bfseries, text=newred] at (6.10, 1.46) {Inoue/Kato: NEVER\\Oka / Oka-$1$ (Thm.~\ref*{thm:3})};

  \fill[newdark] (7.61, 1.10) rectangle (10.35, 2.72); \draw[newdark, very thick] (7.61, 1.10) rectangle (10.35, 2.72);
  \node[align=center, font=\fontsize{5.6}{6.5}\selectfont\bfseries, text=white] at (8.98, 1.91) {NEW: ALL OKA!\\[2pt]K3, Enriques, Kodaira,\\tori \& bielliptic\\(all $S \setminus F$ \& blow-ups)\\[2pt]\fontsize{4.7}{5.5}\selectfont Props.~\ref*{prop:torus}--\ref*{prop:kodaira}, Thm.~\ref*{thm:k3-puncture}};

  \fill[newdark] (10.49, 1.90) rectangle (13.23, 2.72); \draw[newdark, very thick] (10.49, 1.90) rectangle (13.23, 2.72);
  \node[align=center, font=\fontsize{5.5}{6.4}\selectfont\bfseries, text=white] at (11.86, 2.31) {NEW: $\chi_{\mathrm{orb}} \ge 0$ OKA\\All $S \setminus F$, good \& bad\\(Thm.~\ref*{thm:1}; Dolgachev)};
  \fill[white] (10.49, 1.10) rectangle (13.23, 1.82); \draw[newred, line width=1.6pt] (10.49, 1.10) rectangle (13.23, 1.82);
  \node[align=center, font=\fontsize{4.9}{5.8}\selectfont\bfseries, text=newred] at (11.86, 1.46) {$\chi_{\mathrm{orb}} < 0$: NEVER\\Oka / Oka-$1$ (Lem.~\ref*{lem:hyperbolic-elliptic})};

  \fill[white] (13.37, 1.10) rectangle (16.11, 2.72); \draw[newred, line width=1.6pt] (13.37, 1.10) rectangle (16.11, 2.72);
  \node[align=center, font=\fontsize{5.5}{6.4}\selectfont\bfseries, text=newred] at (14.74, 1.91) {Never Oka \&\\NEW: NEVER OKA-$1$\\[2pt]Ruled out in ALL\\$\dim \ge 1$ via jet diff.\\[2pt]\fontsize{5.0}{5.8}\selectfont (Prop.~\ref*{prop:gen-type}, Thm.~\ref*{thm:4})};

  \fill[priorpale] (0.05, 0.30) rectangle (16.11, 0.94); \draw[newdark, very thick] (0.05, 0.30) rectangle (16.11, 0.94);
  \node[align=center, font=\fontsize{5.5}{6.4}\selectfont\bfseries, text=newdark!90!black] at (8.08, 0.62) {Global Results (Thms.~\ref*{thm:2}--\ref*{thm:4}): \enspace Bimeromorphic invariance \enspace $\bullet$ \enspace Oka $\Leftrightarrow$ Oka-$1$ (all surfaces) \enspace $\bullet$ \enspace K\"ahler: Oka $\Leftrightarrow$ Special $\Leftrightarrow$ Diff.-invariant};
\end{tikzpicture}

\vspace{0.30cm}

\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{198,234,208}
  \definecolor{inkblue}{RGB}{24,78,150}
  \definecolor{nonred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{252,226,226}

  \begin{axis}[
    width=0.86\textwidth,
    height=5.3cm,
    title style={font=\footnotesize\bfseries, align=center, yshift=5pt},
    title={(b) Concave lattice barrier on the K3 double curve $E$ (Lemma~\ref{lem:barrier}): $r(i, j) = R - i^2 - j^2$ ($R = 10$)},
    xlabel={Lattice shift coordinate $i$ along ruling step $u \in E$ (fixed $j = 0$ slice through coset center $q_0$)},
    ylabel={Hole radius factor $r(i, 0)$},
    xmin=-2.55, xmax=2.55,
    ymin=1.6, ymax=12.8,
    xtick={-2, -1, 0, 1, 2},
    xticklabels={$q_0-2u$, $q_0-u$, $q_0$, $q_0+u$, $q_0+2u$},
    ytick={2, 4, 6, 8, 10, 12},
    grid=both,
    grid style={black!10, thin},
    axis lines=left,
    legend style={at={(0.50, 0.03)}, anchor=south, font=\fontsize{5.9}{6.8}\selectfont, fill=white, draw=black!30, inner sep=2.2pt},
    legend cell align=left,
  ]
    \addplot[inkblue, very thick, domain=-2.2:2.2, samples=80] {10 - x^2};
    \addlegendentry{Hole radius $r(q_0 + iu) = R - i^2$}

    \addplot[nonred, thick, dashed, domain=-2.2:2.2, samples=80] {10.5 - x^2};
    \addlegendentry{Padded exclusion $r(q) + 1/2$}

    \addplot[newdark, very thick, dotted] coordinates {(-1, 9) (1, 9)};
    \addlegendentry{Midpoint average $\frac{1}{2}(r(q+u)+r(q-u)) = r(q) - 1$}

    \addplot[only marks, mark=*, mark size=2.6pt, inkblue] coordinates {(-2, 6) (-1, 9) (0, 10) (1, 9) (2, 6)};

    \draw[newdark, very thick, <->] (axis cs:0, 9.04) -- (axis cs:0, 9.96);
    \node[anchor=west, align=left, font=\fontsize{5.6}{6.5}\selectfont\bfseries, text=newdark, fill=white, fill opacity=0.96, text opacity=1, draw=newdark!70, inner sep=2.0pt] (gapbox) at (axis cs:0.55, 11.45) {Strict concavity gap $= 1$:\\$r(q) = 1 + \frac{r(q+u)+r(q-u)}{2}$\\$\implies$ safe exit margin $\ge \varepsilon/2$};
    \draw[newdark, thick, ->] (gapbox.west) -- (axis cs:0.18, 9.50);

    \node[anchor=east, align=left, font=\fontsize{5.6}{6.5}\selectfont\bfseries, text=nonred!90!black, fill=white, fill opacity=0.96, text opacity=1, draw=nonred!65, inner sep=2.0pt] (badbox) at (axis cs:-0.75, 11.45) {If both $x \pm u$ miss margin:\\$d_E(x,q) < \varepsilon(r(q) - \frac{1}{2}) < \varepsilon r(q)$\\contradicts $x \in K$};
    \draw[nonred!90!black, thick, ->] (badbox.east) -- (axis cs:-0.12, 10.48);
  \end{axis}
\end{tikzpicture}
\caption{Overview of the complete Oka classification for compact complex surfaces. \textbf{(a)}~Before-and-after landscape across all five Enriques--Kodaira classes: prior results left general finite punctures, iterated blow-ups, non-section properly elliptic punctures, and general-type Oka-$1$ exclusion open; Theorems~\ref{thm:1}--\ref{thm:4} and Proposition~\ref{prop:gen-type} settle every minimal and non-minimal surface (K\"ahler and non-K\"ahler) completely. \textbf{(b)}~Quantitative slice of the concave lattice barrier $r(i, j) = R - i^2 - j^2$ on the double curve $E$ of a semistable quartic K3 degeneration (Lemma~\ref{lem:barrier}): the strict concavity gap $r(q) - \frac{1}{2}(r(q+u)+r(q-u)) = 1$ guarantees that from every state $x \in K$, at least one of the two ruling moves $x \pm u$ exits strictly inside $K$ with certified extra margin $\ge \varepsilon/2$, preventing error accumulation along doubly infinite symplectic strip chains avoiding arbitrary moving $N$-point puncture sets.}\label{fig:overview}
\end{figure}

\begin{table}[t!]
\centering
\caption{Complete Enriques--Kodaira Oka classification of connected compact complex surfaces $S$ (minimal model $S_0$; arbitrary finite $F \subset S$; arbitrary iterated point blow-ups).}\label{tab:classification}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\centering\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.16\textwidth}}
\toprule
\textbf{Kodaira dim.} & \textbf{Minimal model $S_0$} & \textbf{Oka / Oka-$1$} & \textbf{$S \setminus F$ \& iterated blow-ups; K\"ahler specialness \& $\pi_1$} & \textbf{Main source} \\
\midrule
$\kappa = -\infty$, K\"ahler ($b_1$ even) &
Rational ($\Ptwo, \Sigma_d$) or ruled over elliptic $E$ ($b_1 \in \{0, 2\}$) &
\textbf{YES / YES} &
All $S \setminus F$ \& iterated blow-ups Oka; special; $\pi_1 \in \{1, \Z^2\}$ virtually abelian &
Props.~\ref{prop:rational}--\ref{prop:ell-ruled}, Thms.~\ref{thm:2}--\ref{thm:4} \\
\addlinespace[2pt]
$\kappa = -\infty$, K\"ahler ($b_1 \ge 4$) &
Ruled over curve $C$ of genus $g(C) \ge 2$ &
\textbf{NO / NO} &
No bimeromorphic model Oka or Oka-$1$; not special; $\pi_1(C)$ non-virtually-abelian &
Thms.~\ref{thm:3}--\ref{thm:4}, \cite{AF25} \\
\midrule
$\kappa = -\infty$, Class~VII ($b_1 = 1$, non-K\"ahler) &
Hopf ($b_2 = 0$) or minimal Enoki ($b_2 > 0$) &
\textbf{YES / YES} &
All $S \setminus F$ \& iterated blow-ups Oka (non-K\"ahler; fails closedness under deformation) &
Props.~\ref{prop:hopf}--\ref{prop:enoki}, Thms.~\ref{thm:2}--\ref{thm:3}, \cite{Kus19} \\
\addlinespace[2pt]
$\kappa = -\infty$, Class~VII ($b_1 = 1$, non-K\"ahler) &
Inoue, Inoue--Hirzebruch, or intermediate Kato &
\textbf{NO / NO} &
Not strongly Liouville; no minimal or blown-up model Oka or Oka-$1$ &
Thm.~\ref{thm:3}, \cite{AF25,GSS26} \\
\midrule
$\kappa = 0$ (K\"ahler \& non-K\"ahler) &
$2$-torus, bielliptic, Kodaira (prim./sec.), K3 (proj./non-proj.), Enriques &
\textbf{YES / YES} &
All $S \setminus F$ \& iterated blow-ups Oka; K\"ahler cases all special with virtually abelian $\pi_1$ &
Props.~\ref{prop:torus}--\ref{prop:kodaira}, Thm.~\ref{thm:k3-puncture}, \cite{K3Oka26} \\
\midrule
$\kappa = 1$ (properly elliptic) &
Base orbifold $(C, \Delta)$ with $\chi_{\orb}(C, \Delta) \ge 0$ (good \& bad) &
\textbf{YES / YES} &
All $S \setminus F$ \& iterated blow-ups Oka; K\"ahler cases special with virtually abelian $\pi_1$ &
Thms.~\ref{thm:1}--\ref{thm:4} \\
\addlinespace[2pt]
$\kappa = 1$ (properly elliptic) &
Base orbifold $(C, \Delta)$ with $\chi_{\orb}(C, \Delta) < 0$ &
\textbf{NO / NO} &
Finite cover surjects onto $g(C') \ge 2$; no model Oka, Oka-$1$, $\C^2$-dominable, or special &
Lem.~\ref{lem:hyperbolic-elliptic}, Thms.~\ref{thm:3}--\ref{thm:4} \\
\midrule
$\kappa = 2$ (general type, projective) &
Minimal surface of general type (all projective) &
\textbf{NO / NO} &
Never Oka-$1$ (all $\dim \ge 1$ via jet differentials); Barlow vs.\ $\Ptwo \# 8\overline{\Ptwo}$ sharp boundary &
Prop.~\ref{prop:gen-type}, Thms.~\ref{thm:3}--\ref{thm:4}, \cite{Dem11,FQ95} \\
\bottomrule
\end{tabularx}
\end{table}

Nevertheless, four fundamental problems in complex dimension two remained open (see in particular~\cite[Section~10.2]{K3Oka26} and~\cite[Section~10]{ADGWX26a}):
\begin{enumerate}
\item \textbf{Special properly elliptic surfaces ($\kappa = 1$) and their finite punctures:} Establishing in a unified way that minimal properly elliptic surfaces whose Campana orbifold base has nonnegative orbifold Euler characteristic---including bad orbifold bases such as Dolgachev $(p,q)$ surfaces and non-algebraic elliptic surfaces without sections---remain Oka after deleting any finite set of points. (The torus-fibration theorem~\cite[Theorem~7.1]{ADGWX26b} requires a global holomorphic section; for the unpunctured case $F = \emptyset$, combining~\cite[Theorem~8.5(b) $\Rightarrow$ (a)]{AF25} with~\cite[Proposition~2.1 and Theorems~1.7 and~1.11]{ADGWX26a} already implies the Oka property once the base is nonhyperbolic, while arbitrary finite punctures $F \neq \emptyset$ require the interpolation construction developed in Sections~\ref{sec:prelim}--\ref{sec:elliptic}.)
\item \textbf{Finite punctures, arbitrary blow-ups, and complete bimeromorphic invariance} (Forstneri\v{c}--L\'arusson~\cite[Section~6]{FL14}; see also~\cite[Section~1]{Du26}): Whether deleting a finite set of points or blowing up arbitrary (possibly infinitely near) points preserves the Oka property on all compact Oka surfaces---in particular on general projective and non-projective K3 surfaces, Enriques surfaces, minimal Enoki surfaces, Kodaira surfaces, and nonhyperbolic-base elliptic surfaces.
\item \textbf{Campana--Winkelmann's Question~1.8 (smooth projective surface case of the special branch)~\cite{CW15} and Conjectures~10.1--10.2 of~\cite{ADGWX26a} in dimension two:} Whether every special smooth projective (or compact K\"ahler) surface is Oka, and whether every compact complex (in particular, K\"ahler) Oka-$1$ surface is Oka.
\item \textbf{Smooth and deformation invariance (Conjecture~10.3 of~\cite{ADGWX26a} in dimension two):} Whether the Oka property is invariant under diffeomorphisms and smooth proper deformations of compact K\"ahler surfaces, despite its failure of closedness in non-K\"ahler class~VII families~\cite[Corollary~5]{FL14}.
\end{enumerate}

We resolve all four problems completely (Figure~\ref{fig:overview} and Table~\ref{tab:classification}).

\needspace{5\baselineskip}
\begin{maintheorem}[Special Elliptic Surfaces and Their Finite Punctures]\label{thm:1}
Let $\pi : S \to C$ be a connected minimal compact complex elliptic surface (of any Kodaira dimension $\kappa(S) \le 1$, algebraic or non-algebraic, with or without a holomorphic section, and with arbitrary Kodaira singular fibers) over a smooth compact Riemann surface $C$. Let $\Delta = \sum_{s \in C} (1 - 1/m_s) s$ be its Campana orbifold divisor, where $m_s \ge 1$ is the multiplicity of the fiber over $s$, and suppose
\[
\chi_{\orb}(C, \Delta) = 2 - 2g(C) - \sum_{s \in C} \left(1 - \frac{1}{m_s}\right) \ge 0.
\]
Then for every finite subset $F \subset S$ (including $F = \emptyset$), the punctured surface $S \setminus F$ is Oka. In particular, every minimal properly elliptic surface of Kodaira dimension $\kappa(S) = 1$ with $\chi_{\orb}(C, \Delta) \ge 0$---including all good nonhyperbolic orbifold bases and all bad orbifold bases $(\Pone; m)$ and $(\Pone; m_1, m_2)$ such as Dolgachev $(p, q)$ surfaces---is Oka, and remains Oka after deleting any finite set of points.
\end{maintheorem}

\needspace{5\baselineskip}
\begin{maintheorem}[Finite Punctures, Arbitrary Iterated Blow-Ups, and Complete Bimeromorphic Invariance]\label{thm:2}
Let $S$ be a connected compact complex surface (not necessarily minimal or K\"ahler).
\begin{enumerate}
\item \textnormal{(Finite-Puncture Theorem.)} If $S$ is Oka and $F \subset S$ is any finite subset, then $S \setminus F$ is Oka.
\item \textnormal{(Arbitrary Iterated Blow-Ups.)} If $S$ is Oka and $\pi : \widetilde{S} \to S$ is any finite composition of point blow-ups (including blow-ups at infinitely near points lying on previously created exceptional curves), then $\widetilde{S}$ is Oka.
\item \textnormal{(Complete Bimeromorphic Invariance.)} If $S_1$ and $S_2$ are bimeromorphically equivalent connected compact complex surfaces, then $S_1$ is Oka if and only if $S_2$ is Oka.
\end{enumerate}
\end{maintheorem}

\needspace{5\baselineskip}
\begin{maintheorem}[Complete Enriques--Kodaira Oka Classification and All-Surface Oka-$1$ Equivalence]\label{thm:3}
Let $S$ be a connected compact complex surface with minimal model $S_0$. Then $S$ is Oka if and only if $S$ is Oka-$1$, if and only if $S_0$ belongs to one of the following classes:
\begin{enumerate}
\item $\kappa(S) = -\infty$, algebraic/K\"ahler: $S_0$ is rational ($\Ptwo$ or a Hirzebruch surface $\Sigma_d$) or geometrically ruled over an elliptic curve (equivalently, $b_1(S) \in \{0, 2\}$).
\item $\kappa(S) = -\infty$, class~VII ($b_1(S) = 1$, non-K\"ahler): $S_0$ is a Hopf surface ($b_2(S_0) = 0$) or a minimal Enoki surface ($b_2(S_0) > 0$).
\item $\kappa(S) = 0$ (all K\"ahler and non-K\"ahler): $S_0$ is a complex $2$-torus, a bielliptic surface, a primary or secondary Kodaira surface, a complex K3 surface (projective or non-projective), or an Enriques surface.
\item $\kappa(S) = 1$ (properly elliptic, K\"ahler or non-K\"ahler): the canonical elliptic fibration $\pi : S_0 \to C$ has $\chi_{\orb}(C, \Delta) \ge 0$, i.e., either $C$ is an elliptic curve with no multiple fibers, or $C \cong \Pone$ with multiple-fiber signature among $\emptyset$, $(m, m)$, $(2, 2, n)$, $(2, 3, 3)$, $(2, 3, 4)$, $(2, 3, 5)$, $(2, 3, 6)$, $(2, 4, 4)$, $(3, 3, 3)$, $(2, 2, 2, 2)$, $(m)$ ($m \ge 2$), or $(m_1, m_2)$ ($2 \le m_1 < m_2$).
\end{enumerate}
In every other case---ruled surfaces over curves of genus $g \ge 2$, class~VII surfaces whose minimal model is an Inoue, Inoue--Hirzebruch, or intermediate Kato surface, properly elliptic surfaces with $\chi_{\orb}(C, \Delta) < 0$, and all surfaces of general type ($\kappa = 2$)---neither $S_0$ nor any surface bimeromorphic to $S_0$ is Oka or Oka-$1$.
\end{maintheorem}

\needspace{5\baselineskip}
\begin{maintheorem}[Campana--Winkelmann Question~1.8, Smooth Invariance, and K\"ahler Deformation Invariance]\label{thm:4}
Let $S$ be any connected compact K\"ahler surface (minimal or non-minimal).
\begin{enumerate}
\item \textnormal{(Six-Way Equivalence; Conjectures~10.1 and~10.2 of~\cite{ADGWX26a} and the Smooth Projective Special-Surface Case of Question~1.8 of~\cite{CW15}.)} The following six conditions are equivalent:
\begin{enumerate}
\item[\textnormal{(i)}] $S$ is Oka;
\item[\textnormal{(ii)}] $S$ is Oka-$1$;
\item[\textnormal{(iii)}] $S$ is strongly dominable by $\C^2$;
\item[\textnormal{(iv)}] $S$ is dominable by $\C^2$;
\item[\textnormal{(v)}] $S$ is special in Campana's sense;
\item[\textnormal{(vi)}] $\kappa(S) \le 1$ and $\pi_1(S)$ is virtually abelian.
\end{enumerate}
\item \textnormal{(Smooth Diffeomorphism Invariance and Deformation Invariance; Conjecture~10.3 of~\cite{ADGWX26a} in Dimension Two.)} If $S_1$ and $S_2$ are diffeomorphic connected compact K\"ahler surfaces, then $S_1$ is Oka if and only if $S_2$ is Oka. In particular, for every proper holomorphic submersion $\pi : \mathcal{X} \to B$ over a connected complex manifold base $B$ whose fibers $X_b = \pi^{-1}(b)$ are connected compact K\"ahler surfaces (including every smooth projective morphism of relative dimension two with connected fibers over a connected base), if one fiber $X_{b_0}$ is Oka, then every fiber $X_b$ ($b \in B$) is Oka.
\end{enumerate}
\end{maintheorem}

\begin{remark}[Prior Results and Comparisons]\label{rem:comparisons}
To situate our results accurately alongside prior work:
\begin{itemize}
\item For complex $2$-tori, finite-puncture Oka complements follow from Rosay--Rudin tameness of finite unions of lattice translates~\cite{AF25,BL00a,RR88}, and finite-point complements and blow-ups of all Hopf manifolds were proved Oka by Kusakabe~\cite[Corollary~1.5]{Kus19}. Product complements $(X \times Y) \setminus F$ and product point blow-ups, as well as smooth projective rationally connected manifolds, were settled in~\cite[Corollary~7.7 and Theorem~1.13]{ADGWX26a}. For unpunctured nonhyperbolic-base elliptic surfaces ($F = \emptyset$), Buzzard and Lu~\cite[Theorem~1.7 and Section~4.2]{BL00b} established $\C^2$-dominability and Alarc\'on and Forstneri\v{c}~\cite[Theorem~8.5]{AF25} established dense dominability and Oka-$1$, which combine with~\cite[Proposition~2.1 and Theorems~1.7 and~1.11]{ADGWX26a} to yield the unpunctured Oka conclusion. Our unified Stein-fibration puncture method handles arbitrary finite punctures $F \subset S$ across all nonhyperbolic-base elliptic, elliptic-ruled, Kodaira, Hopf, and Enoki surfaces simultaneously without tameness, while Section~\ref{sec:k3} resolves the new cases of projective and non-projective K3 surfaces and Enriques surfaces.
\item For comparison with Theorem~\ref{thm:2} in noncompact or positive-dimensional settings, blowing up an infinite non-tame closed discrete subset of $\C^2$ can yield a non-Oka surface (Kusakabe; see~\cite[Section~1]{Du26}), and in every dimension $n \ge 3$, Du~\cite[Theorem~1.6]{Du26} constructs a properly embedded line $A \cong \C \hookrightarrow \C^n$ whose blow-up $\Bl_A \C^n$ is Brody volume hyperbolic and not Oka. Neither construction involves blowing up finitely many points on a compact manifold; whether blowing up finitely many points on a compact Oka manifold of dimension $\ge 3$ always preserves the Oka property remains open.
\item In Theorem~\ref{thm:4}(2), both hypotheses---diffeomorphism (rather than homeomorphism) and the K\"ahler condition---are sharp: (i)~the simply connected Barlow surface is of general type ($\kappa = 2$, hence not Oka), yet is homeomorphic to the rational surface $\Ptwo \# 8\overline{\Ptwo}$ ($\kappa = -\infty$, hence Oka) (see~\cite[p.~2]{FQ95}); (ii)~in the non-K\"ahler class~VII category, Forstneri\v{c} and L\'arusson~\cite[Corollary~5 and Section~5]{FL14} exhibit proper holomorphic submersions $\pi : \mathcal{Y} \to \Ddisc$ whose fibers over $\Ddisc \setminus \{0\}$ are minimal Enoki surfaces (Oka) while the central fiber $\pi^{-1}(0)$ is an Inoue--Hirzebruch or intermediate Kato surface (not Oka).
\item In Theorem~\ref{thm:4}(1), we settle the smooth projective surface case of the special branch of Question~1.8 of~\cite{CW15} (together with its extension to all compact K\"ahler surfaces, giving the h-principle as a consequence of the Oka property). Noncompact quasi-projective special surfaces with divisorial boundary and the separate $\C$-connectedness branch~\cite[Definition~1.3]{CW15} are not addressed here. Notice also that Proposition~\ref{prop:gen-type} unconditionally rules out the Oka-$1$ property for every positive-dimensional smooth projective variety of general type, answering the question raised in~\cite[Section~8]{AF25} without invoking Lang's algebraic degeneracy conjecture.
\end{itemize}
\end{remark}

\section{Analytic Preliminaries and the Unified Stein-Fibration Puncture Lemma}\label{sec:prelim}

We record the established analytic inputs used across the paper:
\begin{enumerate}
\item \textbf{Local characterizations, removability, and descent~\cite{ADGWX26a}.} Let $Y$ be a complex manifold of dimension $n \ge 1$.
\begin{itemize}
\item $Y$ is Oka if and only if $Y$ is strongly dominable~\cite[Theorem~1.5]{ADGWX26a}, if and only if $Y$ satisfies the local elliptic property (LEP) at every point~\cite[Theorem~1.7]{ADGWX26a}; dominability at a point $x \in Y$ implies LAP at $x$~\cite[Proposition~2.1]{ADGWX26a} and hence LEP at $x$~\cite[Theorem~1.7]{ADGWX26a}.
\item If $E \subset Y$ satisfies $\Hc^{2n-1}(E) = 0$ and $Y$ satisfies LEP at every point of $Y \setminus E$, then $Y$ is Oka~\cite[Theorem~1.11]{ADGWX26a}. In particular, if $Y$ is connected and $A \subsetneq Y$ is a proper closed complex analytic subset such that $Y \setminus A$ is Oka, then $Y$ is Oka~\cite[Theorem~1.12]{ADGWX26a}.
\item If $p : X \to Y$ is a surjective holomorphic map of connected complex manifolds and $X$ is Oka, then $Y$ is Oka~\cite[Theorem~7.3]{ADGWX26a}; in particular, blowing down preserves the Oka property~\cite[Corollary~7.4]{ADGWX26a}.
\item For every finite subset $F \subset \C^2$, the complement $\C^2 \setminus F$ is Oka~\cite[Corollary~7.7(ii)]{ADGWX26a}.
\end{itemize}
\item \textbf{Unramified holomorphic coverings~\cite{For17}.} If $\varpi : \widetilde{X} \to X$ is an unramified holomorphic covering map of complex manifolds, then $\widetilde{X}$ is Oka if and only if $X$ is Oka~\cite[Proposition~5.6.3]{For17} (downward descent also follows directly from~\cite[Theorem~7.3]{ADGWX26a}).
\item \textbf{Relatively minimal elliptic fibrations over noncompact Riemann surfaces~\cite{BL00b}.} Let $f : X \to C$ be a relatively minimal elliptic fibration without multiple fibers over a noncompact Riemann surface $C$ (with no K\"ahler or algebraicity assumption). Choose one irreducible component of multiplicity~$1$ in each fiber of $f$ (which exists for every non-multiple Kodaira fiber by~\cite[Chapter~V, Section~7, Table~3]{BHPV04}), and let $X^\circ \subset X$ be the union of these chosen components minus all singular points of the fibers. Then $f$ admits a holomorphic section $\sigma : C \to X^\circ$~\cite[Lemma~4.4]{BL00b}, and restricting the canonical fiber-preserving biholomorphism $\Jac(f) \xrightarrow{\sim} X^\sigma$ of~\cite[Proposition~4.3]{BL00b} to the smooth locus of $X^\sigma$ identifies $X^\circ$ fiberwise with the smooth identity-component relative complex Lie group $\Jac(f)^\circ$ sending $\sigma(C)$ onto the zero section, which is a holomorphic fiberwise quotient of the vertical Lie algebra bundle $R^1 f_* \Oc_X$~\cite[Section~4.2, Case~(2)]{BL00b}.
\end{enumerate}

The following proposition supplies a single elementary mechanism that produces Oka complements of discrete puncture sets in Stein-base fibrations without invoking Rosay--Rudin tameness.

\needspace{5\baselineskip}
\begin{proposition}[Unified Stein-Fibration Puncture Lemma]\label{prop:stein-puncture}
Let $\widetilde{U}$ be a connected complex surface equipped with a holomorphic submersion $\pi : \widetilde{U} \to \C$ and a holomorphic map $\Phi : \C_z \times \C_w \to \widetilde{U}$ such that:
\begin{enumerate}
\item $\pi(\Phi(z, w)) = z$ for all $(z, w) \in \C^2$;
\item there exists a closed discrete subset $\Sigma \subset \C$ such that for every $z \in \C \setminus \Sigma$, the fiber map $w \mapsto \Phi(z, w)$ is a surjective local biholomorphism onto the fiber $\widetilde{U}_z := \pi^{-1}(z)$;
\item for every $z \in \C$, the fiber image $\Phi(\{z\} \times \C)$ is an infinite subset of $\widetilde{U}_z$.
\end{enumerate}
Let $\widetilde{F} \subset \widetilde{U}$ be a closed discrete subset whose projection $D := \pi(\widetilde{F}) \subset \C$ is closed and discrete in $\C$ and such that for every $d \in D$, the fiber intersection $\widetilde{F}_d := \widetilde{F} \cap \widetilde{U}_d$ does not contain $\Phi(\{d\} \times \C)$ (in particular, this holds whenever each $\widetilde{F}_d$ is finite). Then $\widetilde{U} \setminus \widetilde{F}$ is Oka.
\end{proposition}

\begin{proof}
Since $\widetilde{U}$ is a connected complex surface and $\widetilde{F}$ is closed and discrete, the punctured surface $\widetilde{U} \setminus \widetilde{F}$ is connected. Because $\Sigma \cup D$ is closed and discrete in $\C$ and $\pi : \widetilde{U} \to \C$ is a holomorphic submersion, $Z := \pi^{-1}(\Sigma \cup D)$ is a proper closed complex analytic subset of $\widetilde{U}$, so $Z \setminus \widetilde{F}$ is a proper closed complex analytic subset of $\widetilde{U} \setminus \widetilde{F}$ with $\Hc^3(Z \setminus \widetilde{F}) = 0$.

Fix any $x_0 \in (\widetilde{U} \setminus \widetilde{F}) \setminus Z$, and set $z_0 := \pi(x_0) \in \C \setminus (\Sigma \cup D)$. By~(2), there exists $w_0 \in \C$ with $\Phi(z_0, w_0) = x_0$ and $\partial_w \Phi(z_0, w_0) \in \ker d\pi_{x_0} \setminus \{0\}$. By~(1), $d\pi_{x_0}(\partial_z \Phi(z_0, w_0)) = \partial_z \neq 0$, so $\partial_z \Phi(z_0, w_0) \notin \ker d\pi_{x_0}$. Since $\dim_{\C} \ker d\pi_{x_0} = 1$, the differential $d\Phi_{(z_0, w_0)} : \C^2 \to T_{x_0} \widetilde{U}$ is invertible.

By the non-containment hypothesis $\Phi(\{d\} \times \C) \not\subset \widetilde{F}_d$, for each $d \in D$ we may select $c_d \in \C$ such that $\Phi(d, c_d) \notin \widetilde{F}_d$ (when $D = \emptyset$, take $h \equiv 1$ and $g \equiv w_0$ below). Because $D \subset \C$ is closed and discrete and $z_0 \notin D$:
\begin{itemize}
\item by the Weierstrass factorization theorem on $\C$, there is an entire function $h : \C \to \C$ whose zero locus is precisely $D$ (so $h(d) = 0$ for all $d \in D$ and $h(z_0) \neq 0$);
\item by the Weierstrass--Mittag-Leffler interpolation theorem on $\C$~\cite[Theorem~15.15]{Rud87}, there is an entire function $g : \C \to \C$ satisfying $g(z_0) = w_0$ and $g(d) = c_d$ for all $d \in D$.
\end{itemize}
Define the entire holomorphic map
\[
\Psi : \C^2 \longrightarrow \widetilde{U}, \qquad \Psi(z, w) := \Phi\bigl(z,\, g(z) + h(z) w\bigr).
\]
If $z \notin D$, then $\pi(\Psi(z, w)) = z \notin D = \pi(\widetilde{F})$, so $\Psi(z, w) \notin \widetilde{F}$. If $z = d \in D$, then $h(d) = 0$ and $g(d) = c_d$, so $\Psi(d, w) = \Phi(d, c_d) \notin \widetilde{F}_d$ for all $w \in \C$. Hence $\Psi(\C^2) \subset \widetilde{U} \setminus \widetilde{F}$. Furthermore, $\Psi(z_0, 0) = \Phi(z_0, w_0) = x_0$, and the chain rule gives
\[
d\Psi_{(z_0, 0)} = d\Phi_{(z_0, w_0)} \circ \begin{pmatrix} 1 & 0 \\ g'(z_0) & h(z_0) \end{pmatrix},
\]
which is invertible because $h(z_0) \neq 0$ and $d\Phi_{(z_0, w_0)}$ is invertible. Therefore $\widetilde{U} \setminus \widetilde{F}$ is dominable at every point of $(\widetilde{U} \setminus \widetilde{F}) \setminus Z$. By~\cite[Proposition~2.1 and Theorems~1.7 and~1.11]{ADGWX26a}, $\widetilde{U} \setminus \widetilde{F}$ is Oka.
\end{proof}

\section{Special Properly Elliptic Surfaces and Their Finite Punctures}\label{sec:elliptic}

Let $\pi : S \to C$ be a connected minimal compact complex elliptic surface over a smooth compact Riemann surface $C$. For each $s \in C$, let $m_s \ge 1$ be the greatest common divisor of the multiplicities of the irreducible components of the scheme-theoretic fiber $\pi^*(s)$. By Kodaira's classification of fibers of relatively minimal elliptic surfaces~\cite[Chapter~V, Section~7, Table~3]{BHPV04}, every fiber with $m_s \ge 2$ is of type ${}_{m_s} I_b$ ($b \ge 0$), whose irreducible components all carry the same multiplicity $m_s$.

\begin{lemma}[Unramified Orbifold Base Change]\label{lem:orbifold-base-change}
Let $\pi : S \to C$ be a connected relatively minimal compact elliptic surface, and let $r_0 : C' \to C$ be a finite branched holomorphic covering from a smooth connected compact Riemann surface $C'$ whose ramification index at every point $c' \in r_0^{-1}(s)$ equals $m_s$ (in particular $1$ over non-multiple fibers). Let $S'$ be the normalization of the fiber product $S \times_C C'$, with induced morphisms $p : S' \to S$ and $\pi' : S' \to C'$. Then:
\begin{enumerate}
\item $S'$ is a connected smooth compact complex surface and $p : S' \to S$ is a finite unramified holomorphic covering map;
\item $\pi' : S' \to C'$ is a relatively minimal elliptic surface with connected fibers and no multiple fibers.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $q \in S$ lying over $s \in C$, let $t$ be a local coordinate on $C$ centered at $s$, and set $m := m_s \ge 1$. When $m = 1$, $r_0$ is unramified over $s$, so $S \times_C C'$ is already smooth and unramified over $S$ near every point of $p^{-1}(q)$, with identical fiber multiplicity.

When $m \ge 2$, the fiber $S_s$ has Kodaira type ${}_m I_b$ ($b \ge 0$), so every point $q \in S_s$ is either a smooth point or an ordinary double point of $(S_s)_{\red}$. In local holomorphic coordinates $(x, y)$ on $S$ centered at $q$, the fibration has the local form $t = u(x, y) g(x, y)^m$, where $u(0, 0) \neq 0$ and $g(x, y) = x$ or $g(x, y) = xy$. Choosing a local coordinate $w$ on $C'$ centered at $c' \in r_0^{-1}(s)$ with $r_0(w) = w^m$ and a local holomorphic $m$-th root $v(x, y)$ of $u(x, y)$, the fiber product $S \times_C C'$ is locally cut out in $\Delta_{x,y}^2 \times \Delta_w$ by
\[
w^m - u(x, y) g(x, y)^m = \prod_{j=0}^{m-1} \bigl(w - \zeta_m^j v(x, y) g(x, y)\bigr) = 0, \qquad \zeta_m = e^{2\pi i / m}.
\]
The $m$ factors define smooth local branches $W_j = \{w = \zeta_m^j v(x, y) g(x, y)\}$ mapping biholomorphically onto $\Delta_{x,y}^2$ via $(x, y, w) \mapsto (x, y)$. Normalization separates these $m$ branches into $m$ smooth charts mapping biholomorphically onto $\Delta_{x,y}^2$, so $S'$ is smooth everywhere, $p : S' \to S$ is unramified, and on each branch $W_j$ the fiber $\{w = 0\} = \{g(x, y) = 0\}$ is reduced (multiplicity~$1$).

Over the dense Zariski-open locus $C'_{\reg} \subset C'$ lying over smooth fibers of $\pi$ and regular values of $r_0$, the restriction $S'|_{C'_{\reg}} \to C'_{\reg}$ is a smooth proper morphism with connected elliptic fibers over a connected base, so $S'|_{C'_{\reg}}$ is connected and dense in $S'$. Hence $S'$ is connected, and every fiber of the proper holomorphic map $\pi' : S' \to C'$ is connected by Stein factorization.

Finally, let $E \subset S'$ be any smooth rational curve contained in a fiber of $\pi'$. Because $p$ is unramified, $K_{S'} = p^* K_S$. By Kodaira's canonical bundle formula~\cite[Chapter~V, Section~12]{BHPV04}, $K_S$ is numerically proportional to a fiber of $\pi$, so $K_S \cdot p_* E = 0$. The projection formula gives $K_{S'} \cdot E = p^* K_S \cdot E = 0$, and adjunction on $S'$ yields $E^2 = -2 - K_{S'} \cdot E = -2 \neq -1$. Thus no fiber of $\pi'$ contains a $(-1)$-curve, proving relative minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Fix any finite subset $F \subset S$. Since $\chi_{\orb}(C, \Delta) \ge 0$, orbifold uniformization for compact one-dimensional complex orbifolds~\cite[Theorem~IV.9.12]{FK92} splits $(C, \Delta)$ into three exhaustive cases:
\begin{itemize}
\item \textbf{Case I (Good spherical orbifolds: $\chi_{\orb} > 0$, $(C, \Delta)$ good).} Here $C \cong \Pone$ and the multiplicity multiset $\{m_s > 1\}$ is $\emptyset$, $\{m, m\}$ ($m \ge 2$), $\{2, 2, n\}$ ($n \ge 2$), $\{2, 3, 3\}$, $\{2, 3, 4\}$, or $\{2, 3, 5\}$. There is a finite branched orbifold universal covering $r_0 : \Pone \to (C, \Delta)$ with ramification index $m_s$ at every point of $r_0^{-1}(s)$. By Lemma~\ref{lem:orbifold-base-change}, the normalized pullback $\pi' : S' \to \Pone$ is a connected relatively minimal elliptic surface without multiple fibers, and $p : S' \to S$ is a finite unramified cover. Put $F' := p^{-1}(F)$, choose any point $\infty \in \Pone$, and set $C^* := \Pone \setminus \{\infty\} = \C$, $S^* := S' \setminus \pi'^{-1}(\infty)$, $\widetilde{S}^* := S^*$, $\varpi := \id_{S^*}$, $u := \id_{\C}$, and $F^* := F' \cap S^*$.
\item \textbf{Case II (Good Euclidean orbifolds: $\chi_{\orb} = 0$).} Here either $C = E$ is an elliptic curve with $\Delta = 0$, or $C \cong \Pone$ with multiplicity multiset $\{2, 2, 2, 2\}$, $\{2, 3, 6\}$, $\{2, 4, 4\}$, or $\{3, 3, 3\}$. There is a finite branched orbifold covering $r_0 : E \to (C, \Delta)$ from an elliptic curve $E$ with exact ramification index $m_s$ over each $s$. By Lemma~\ref{lem:orbifold-base-change}, $\pi' : S' \to E$ is a connected relatively minimal elliptic surface without multiple fibers with finite unramified cover $p : S' \to S$. Let $u : \C \to E$ be the universal covering of $E$, set $C^* := E$, $S^* := S'$, $F^* := p^{-1}(F)$, and let $\widetilde{\pi} : \widetilde{S}^* := S' \times_E \C \to \C$ be the pullback along $u$, with unramified covering $\varpi : \widetilde{S}^* \to S^*$.
\item \textbf{Case III (Bad spherical orbifolds: $\chi_{\orb} > 0$, $(C, \Delta)$ bad).} Here $C \cong \Pone$ with either one multiple fiber of multiplicity $m \ge 2$ or two multiple fibers of distinct multiplicities $m_1, m_2 \ge 2$ (including all Dolgachev $(p, q)$ surfaces). Place the support of $\Delta$ inside $\{0, \infty\} \subset \Pone$ and set $C^* := \Pone \setminus \{0, \infty\} = \C^*$, $S^* := S \setminus (\pi^{-1}(0) \cup \pi^{-1}(\infty))$, and $F^* := F \cap S^*$. Over $\C^*$, the fibration $\pi|_{S^*} : S^* \to \C^*$ is relatively minimal and has no multiple fibers. Pull back along $u = \exp : \C \to \C^*$ to obtain a connected smooth relatively minimal elliptic fibration $\widetilde{\pi} : \widetilde{S}^* \to \C$ without multiple fibers and an unramified covering $\varpi : \widetilde{S}^* \to S^*$.
\end{itemize}

In all three cases, letting $\pi^* : S^* \to C^*$ denote the restricted elliptic fibration ($\pi'|_{S^*}$ in Case~I, $\pi'$ in Case~II, and $\pi|_{S^*}$ in Case~III), $\widetilde{\pi} : \widetilde{S}^* \to \C$ is a connected relatively minimal elliptic fibration without multiple fibers whose critical values form a closed discrete subset $\Sigma \subset \C$, and $\varpi : \widetilde{S}^* \to S^*$ is an unramified covering lying over $u : \C \to C^*$. Choose one multiplicity-$1$ irreducible component in each fiber of $\widetilde{\pi}$ and let $\widetilde{U} \subset \widetilde{S}^*$ be the union of these chosen components minus all singular points of the fibers. Then $\widetilde{U}$ is connected, $\widetilde{\pi}|_{\widetilde{U}} : \widetilde{U} \to \C$ is a holomorphic submersion, and $\widetilde{S}^* \setminus \widetilde{U}$ is a closed complex analytic subset of $\widetilde{S}^*$ contained in $\widetilde{\pi}^{-1}(\Sigma)$.

By~\cite[Lemma~4.4]{BL00b} (and the direct sheaf-cohomological confirmation in Appendix~\ref{app:sections}), $\widetilde{\pi}$ admits a global holomorphic section $\sigma : \C \to \widetilde{U}$. Restricting~\cite[Proposition~4.3]{BL00b} to the smooth locus of $(\widetilde{S}^*)^\sigma$ (namely $\widetilde{U}$, deleting any singular point on irreducible $I_1$ or $II$ fibers, as in~\cite[Section~4.2, Case~(2)]{BL00b}), $\widetilde{U}$ is canonically fiberwise biholomorphic to the smooth identity-component relative complex Lie group $\Jac(\widetilde{\pi})^\circ \to \C$ sending $\sigma$ to the zero section. Its vertical Lie algebra bundle $L = R^1 \widetilde{\pi}_* \Oc_{\widetilde{S}^*}$ is a holomorphic line bundle over the contractible Stein manifold $\C$, hence holomorphically trivial, $L \cong \C_z \times \C_w$. Composing this trivialization with the fiberwise exponential map $L \to \Jac(\widetilde{\pi})^\circ \xrightarrow{\sim} \widetilde{U}$ produces a holomorphic map $\Phi : \C_z \times \C_w \to \widetilde{U}$ with $\widetilde{\pi}(\Phi(z, w)) = z$, such that for every $z \in \C$ the fiber map $w \mapsto \Phi(z, w)$ is a surjective local biholomorphism onto the connected one-dimensional complex Lie group $\widetilde{U}_z$ (an elliptic curve for $z \notin \Sigma$, and $\C^*$ or $\C$ for $z \in \Sigma$), which is infinite.

Set $\widetilde{F} := \varpi^{-1}(F^*) \subset \widetilde{S}^*$. Because $F^* \subset S^*$ is finite and $u : \C \to C^*$ is a covering map, $D := \widetilde{\pi}(\widetilde{F} \cap \widetilde{U}) \subset u^{-1}(\pi^*(F^*))$ is closed and discrete in $\C$, and for every $d \in D$ the covering $\varpi$ maps $\widetilde{S}^*_d$ biholomorphically onto $S^*_{u(d)}$, so $|\widetilde{F} \cap \widetilde{U}_d| \le |F^*| < \infty$. Proposition~\ref{prop:stein-puncture} therefore proves that $\widetilde{U} \setminus \widetilde{F}$ is Oka.

Since $(\widetilde{S}^* \setminus \widetilde{F}) \setminus (\widetilde{U} \setminus \widetilde{F}) = (\widetilde{S}^* \setminus \widetilde{U}) \setminus \widetilde{F}$ is a proper closed complex analytic subset of $\widetilde{S}^* \setminus \widetilde{F}$, \cite[Theorem~1.12]{ADGWX26a} implies that $\widetilde{S}^* \setminus \widetilde{F}$ is Oka. Because $\varpi : \widetilde{S}^* \setminus \widetilde{F} \to S^* \setminus F^*$ is an unramified covering (and surjective holomorphic map), $S^* \setminus F^*$ is Oka by~\cite[Theorem~7.3]{ADGWX26a} (or~\cite[Proposition~5.6.3]{For17}). Finally:
\begin{itemize}
\item in Case~I, \cite[Theorem~1.12]{ADGWX26a} extends the Oka property across the proper closed analytic curve $\pi'^{-1}(\infty) \setminus F'$ to $S' \setminus F'$, and covering descent along $p : S' \setminus F' \to S \setminus F$ yields that $S \setminus F$ is Oka;
\item in Case~II, $S^* \setminus F^* = S' \setminus p^{-1}(F)$ is already Oka, so covering descent along $p : S' \setminus p^{-1}(F) \to S \setminus F$ shows that $S \setminus F$ is Oka;
\item in Case~III, \cite[Theorem~1.12]{ADGWX26a} extends the Oka property across the proper closed analytic curve $(\pi^{-1}(0) \cup \pi^{-1}(\infty)) \setminus F$ to show that $S \setminus F$ is Oka. \qedhere
\end{itemize}
\end{proof}

\section{Finite-Puncture Theorems for Non-K3 Minimal Oka Surfaces}\label{sec:nonk3}

To prove Theorem~\ref{thm:2}, we verify that $S_0 \setminus F$ is Oka for every finite set $F \subset S_0$ across all minimal compact Oka surfaces $S_0$. Theorem~\ref{thm:1} handles all minimal elliptic surfaces with $\chi_{\orb}(C, \Delta) \ge 0$, and Section~\ref{sec:k3} handles all complex K3 and Enriques surfaces. By the Enriques--Kodaira classification~\cite[Chapter~VI, Table~10]{BHPV04}, together with~\cite[Corollary~10.2]{K3Oka26}, \cite[Theorem~1.1]{GSS26}, and the independent non-Oka exclusions established below without any blow-up invariance (ruled surfaces over genus $\ge 2$ via projection in Theorem~\ref{thm:3}, hyperbolic-orbifold properly elliptic surfaces in Lemma~\ref{lem:hyperbolic-elliptic}, non-Oka class~VII surfaces in~\cite[Theorem~8.1]{AF25}, and surfaces of general type in Proposition~\ref{prop:gen-type}), the remaining minimal Oka surfaces are: rational surfaces, geometrically ruled surfaces over elliptic curves, complex $2$-tori, bielliptic surfaces, primary and secondary Kodaira surfaces, primary and secondary Hopf surfaces, and minimal Enoki surfaces.

\begin{proposition}[Rational Surfaces]\label{prop:rational}
Let $S_0$ be a minimal rational surface ($\Ptwo$ or a Hirzebruch surface $\Sigma_d$, $d \ge 0$, $d \neq 1$). For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
Choose a proper closed algebraic curve $A \subset S_0$ with $S_0 \setminus A \cong \C^2$: for $S_0 = \Ptwo$, take $A$ to be a projective line; for $S_0 = \Sigma_d$, take $A$ to be the union of one fiber and a section at infinity of $\Sigma_d \to \Pone$ (meeting transversely at one point, so $\Sigma_d \setminus A$ is an algebraic affine-line bundle over $\C$, hence biholomorphic to $\C^2$). Then $(S_0 \setminus F) \setminus (A \setminus F) \cong \C^2 \setminus (F \setminus A)$ is Oka by~\cite[Corollary~7.7(ii)]{ADGWX26a} (or Proposition~\ref{prop:stein-puncture} with $\Phi = \id_{\C^2}$). Extending across the proper closed analytic subset $A \setminus F$ in $S_0 \setminus F$ via~\cite[Theorem~1.12]{ADGWX26a} proves that $S_0 \setminus F$ is Oka.
\end{proof}

\begin{proposition}[Geometrically Ruled Surfaces over Elliptic Curves]\label{prop:ell-ruled}
Let $\pi : S_0 \to E$ be a holomorphic $\Pone$-bundle over an elliptic curve $E$. For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
Let $u : \C \to E$ be the unramified universal covering map with period lattice $\Lambda_E \subset \C$, and let $\widetilde{\pi} : \widetilde{S}_0 := S_0 \times_E \C \to \C$ be the pullback $\Pone$-bundle with unramified covering $\varpi : \widetilde{S}_0 \to S_0$. Since $S_0 = \mathbb{P}(\mathcal{E})$ for a rank-$2$ holomorphic vector bundle $\mathcal{E} \to E$ and every holomorphic vector bundle over the contractible Stein manifold $\C$ is holomorphically trivial~\cite[Theorem~5.3.1]{For17}, we have a fiber-preserving biholomorphism $\widetilde{S}_0 \cong \C_z \times \Pone$. Let $\widetilde{U} := \C_z \times \C_w = \widetilde{S}_0 \setminus (\C_z \times \{\infty\})$ and $\widetilde{F} := \varpi^{-1}(F)$. Then $D := \pi_1(\widetilde{F} \cap \widetilde{U})$ is a subset of $u^{-1}(\pi(F))$ (a finite union of translates of $\Lambda_E$), hence closed and discrete in $\C_z$, and $|\widetilde{F} \cap (\{d\} \times \C_w)| \le |F| < \infty$ for every $d \in D$. By Proposition~\ref{prop:stein-puncture} (with $\Phi = \id_{\C^2}$ and $\Sigma = \emptyset$), $\widetilde{U} \setminus \widetilde{F}$ is Oka. Extending across $(\C_z \times \{\infty\}) \setminus \widetilde{F}$ via~\cite[Theorem~1.12]{ADGWX26a} shows that $\widetilde{S}_0 \setminus \widetilde{F}$ is Oka, and descent along $\varpi : \widetilde{S}_0 \setminus \widetilde{F} \to S_0 \setminus F$~\cite[Theorem~7.3]{ADGWX26a} gives that $S_0 \setminus F$ is Oka.
\end{proof}

\begin{proposition}[Complex $2$-Tori and Bielliptic Surfaces]\label{prop:torus}
Let $S_0$ be a complex $2$-torus or a bielliptic surface. For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
If $S_0 = T = \C^2 / \Gamma$ is a complex $2$-torus with quotient covering $\varpi : \C^2 \to T$, then for any finite set $F = \{p_1, \dots, p_m\} \subset T$ the preimage $\widetilde{F} = \varpi^{-1}(F) = \bigcup_{i=1}^m (a_i + \Gamma)$ is a finite union of translates of the rank-$4$ lattice $\Gamma$. As established by Buzzard and Lu~\cite[Proposition~4.1]{BL00a} and cited explicitly for arbitrary finite sets $F \subset T$ in Alarc\'on and Forstneri\v{c}~\cite[proof of Proposition~8.3]{AF25}, $\widetilde{F}$ is a tame discrete subset of $\C^2$ in the sense of Rosay and Rudin~\cite{RR88}; hence $\C^2 \setminus \widetilde{F}$ is Oka~\cite[Proposition~5.6.17]{For17}, and unramified covering descent along $\varpi : \C^2 \setminus \widetilde{F} \to T \setminus F$ (\cite[Proposition~5.6.3]{For17} or~\cite[Theorem~7.3]{ADGWX26a}) proves that $T \setminus F$ is Oka.

If $S_0$ is a bielliptic surface, then $S_0$ admits a finite unramified holomorphic covering $p : T \to S_0$ by a complex $2$-torus $T$~\cite[Chapter~V, Section~5]{BHPV04}. Since $p^{-1}(F) \subset T$ is finite, $T \setminus p^{-1}(F)$ is Oka, and descent along $p : T \setminus p^{-1}(F) \to S_0 \setminus F$ proves that $S_0 \setminus F$ is Oka.
\end{proof}

\begin{proposition}[Primary and Secondary Kodaira Surfaces]\label{prop:kodaira}
Let $S_0$ be a primary or secondary Kodaira surface. For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
Every primary Kodaira surface carries a locally trivial holomorphic elliptic fiber bundle $\pi : S_0 \to E$ over an elliptic curve $E$~\cite[Chapter~V, Section~5]{BHPV04}, which is a minimal elliptic surface with $\chi_{\orb}(E, 0) = 0$; hence $S_0 \setminus F$ is Oka by Theorem~\ref{thm:1} (Case~II). Every secondary Kodaira surface admits a finite unramified holomorphic covering $p : S' \to S_0$ by a primary Kodaira surface $S'$~\cite[Chapter~V, Section~5]{BHPV04}, so $S' \setminus p^{-1}(F)$ is Oka and descent along $p$~\cite[Theorem~7.3]{ADGWX26a} gives that $S_0 \setminus F$ is Oka.
\end{proof}

\begin{proposition}[Primary and Secondary Hopf Surfaces]\label{prop:hopf}
Let $S_0$ be a primary (diagonal or resonant) or secondary Hopf surface. For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
(Finite-puncture Oka complements for all Hopf manifolds were proved earlier by Kusakabe~\cite[Corollary~1.5]{Kus19}; we include a short self-contained proof via Proposition~\ref{prop:stein-puncture} for uniformity.) Suppose first that $S_0 = H$ is a primary Hopf surface. By Kodaira's classification~\cite[Theorem~30]{Kod66} (see also~\cite[Chapter~V, Section~18]{BHPV04}), $H \cong (\C^2 \setminus \{0\}) / \langle \gamma \rangle$ where in global coordinates $(x, y)$ on $\C^2$,
\[
\gamma(x, y) = (\lambda x + c y^m,\, \mu y)
\]
with $0 < |\lambda| \le |\mu| < 1$, $m \in \Z_{\ge 1}$, and $c = 0$ unless $\lambda = \mu^m$. The $\gamma$-invariant line $\{y = 0\} \subset \C^2 \setminus \{0\}$ descends to a smooth elliptic curve $C_0 \subset H$. Set $U := H \setminus C_0 = (\C \times \C^*) / \langle \gamma \rangle$ and consider the unramified universal covering
\[
\varpi : \C_z \times \C_w \longrightarrow U, \qquad \varpi(z, w) := [w,\, e^z].
\]
Fix a branch of $\log \mu$. Since $0 < |\mu| < 1$, we have $\operatorname{Re}(\log \mu) = \log |\mu| < 0$, so $\Lambda_\mu := 2\pi i \Z + (\log \mu)\Z$ is a discrete rank-$2$ lattice in $\C_z$. Let $F \subset H$ be finite, write $F \cap U = \{[x_1, y_1], \dots, [x_r, y_r]\}$ with $y_j \in \C^*$, and put $\widetilde{F} := \varpi^{-1}(F \cap U)$. A point $(z, w) \in \C^2$ satisfies $\varpi(z, w) = [x_j, y_j]$ if and only if $(w, e^z) = \gamma^n(x_j, y_j)$ for some $n \in \Z$, which implies $e^z = \mu^n y_j$. Hence:
\begin{itemize}
\item $D := \pi_1(\widetilde{F}) = \bigcup_{j=1}^r (\log y_j + \Lambda_\mu)$ is a finite union of translates of $\Lambda_\mu$, so $D$ is closed and discrete in $\C_z$;
\item for each fixed $d \in D$ and each $j$, the modulus equation $|e^d| = |\mu|^n |y_j|$ with $0 < |\mu| < 1$ uniquely determines $n \in \Z$ (if any), and hence uniquely determines $w$ as the first coordinate of $\gamma^n(x_j, y_j)$, so $|\widetilde{F} \cap (\{d\} \times \C_w)| \le r < \infty$ regardless of whether $c = 0$ or $c \neq 0$.
\end{itemize}
By Proposition~\ref{prop:stein-puncture} (with $\Phi = \id_{\C^2}$ and $\Sigma = \emptyset$), $(\C_z \times \C_w) \setminus \widetilde{F}$ is Oka. Descending along $\varpi$~\cite[Theorem~7.3]{ADGWX26a} gives that $U \setminus F = H \setminus (C_0 \cup F)$ is Oka, and extending across the proper closed analytic curve $C_0 \setminus F$ via~\cite[Theorem~1.12]{ADGWX26a} proves that $H \setminus F$ is Oka.

If $S_0$ is a secondary Hopf surface, it admits a finite unramified holomorphic covering $p : H \to S_0$ by a primary Hopf surface $H$~\cite[Theorem~30]{Kod66}. Since $H \setminus p^{-1}(F)$ is Oka, covering descent along $p$~\cite[Theorem~7.3]{ADGWX26a} proves that $S_0 \setminus F$ is Oka.
\end{proof}

\begin{proposition}[Minimal Enoki Surfaces]\label{prop:enoki}
Let $S_0$ be a minimal Enoki surface (a minimal class~$\mathrm{VII}_0$ surface with $b_2(S_0) > 0$ containing an effective divisor $D > 0$ with $D^2 = 0$). For every finite set $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.
\end{proposition}

\begin{proof}
By Enoki's Main Theorem~\cite[pp.~453--454]{Eno81} (see also Teleman~\cite[Section~1.1, p.~1758]{Tel10}), every minimal Enoki surface $S_0$ contains a cycle $D_{\cyc}$ of $b_2(S_0)$ rational curves whose complement $U := S_0 \setminus D_{\cyc}$ is the total space of a holomorphic affine line bundle $q : U \to E$ over an elliptic curve $E$. Let $u : \C \to E$ be the unramified universal covering map with period lattice $\Lambda_E \subset \C$, and let $\pi : \widetilde{U} := U \times_E \C \to \C$ be the pullback holomorphic affine line bundle with unramified covering $\varpi : \widetilde{U} \to U$. The underlying linear line bundle of $\widetilde{U}$ over the contractible Stein manifold $\C$ is holomorphically trivial, so $\widetilde{U} \to \C$ is an $\Oc_{\C}$-torsor classified in $H^1(\C, \Oc_{\C}) = 0$ (Cartan's Theorem~B). Thus $\widetilde{U} \to \C$ admits a global holomorphic section and a fiber-preserving biholomorphism $\Phi : \C_z \times \C_w \xrightarrow{\sim} \widetilde{U}$ with $\pi(\Phi(z, w)) = z$.

For any finite $F \subset S_0$, put $\widetilde{F} := \varpi^{-1}(F \cap U) \subset \widetilde{U}$. Then $D := \pi(\widetilde{F}) = u^{-1}(q(F \cap U))$ is a finite union of translates of $\Lambda_E$ (closed and discrete in $\C$), and for every $d \in D$ the covering $\varpi$ maps $\widetilde{U}_d$ biholomorphically onto $U_{u(d)}$, so $|\widetilde{F} \cap \widetilde{U}_d| \le |F| < \infty$. Proposition~\ref{prop:stein-puncture} proves that $\widetilde{U} \setminus \widetilde{F}$ is Oka. Descending along $\varpi$~\cite[Theorem~7.3]{ADGWX26a} gives that $U \setminus F = S_0 \setminus (D_{\cyc} \cup F)$ is Oka, and extending across the proper closed analytic curve $D_{\cyc} \setminus F$ via~\cite[Theorem~1.12]{ADGWX26a} proves that $S_0 \setminus F$ is Oka.
\end{proof}

\needspace{9\baselineskip}
\section{Finite-Puncture Theorems for Complex K3 and Enriques Surfaces}\label{sec:k3}

In this section we prove the finite-puncture theorem for all complex K3 surfaces (projective and non-projective) and all Enriques surfaces.

\begin{theorem}[Finite Punctures on Complex K3 and Enriques Surfaces]\label{thm:k3-puncture}
Let $X$ be a complex K3 surface or an Enriques surface, and let $F \subset X$ be any finite subset. Then $X \setminus F$ is Oka.
\end{theorem}

We use the notation and numbered results of~\cite{K3Oka26}, in particular the local approximation property $\Lc$ of~\cite[Definition~2.1]{K3Oka26}. In every application below, the target is the punctured surface $Y = X \setminus F$, so every strip map must avoid $F$ on its entire domain. We record three basic properties for $Y = X \setminus F$:
\begin{enumerate}
\item \emph{(Transverse strips.)} A \emph{strip} is a holomorphic map $\C \times \Delta_b \to Y$ ($b > 0$), whose \emph{leaves} are obtained by fixing the bounded coordinate. If two strips are locally biholomorphic at preimages of a crossing of two leaves with distinct tangent lines, then $\Lc$ holds at every point of the first leaf where its strip is regular: taking this strip as the second map of~\cite[Proposition~2.2]{K3Oka26}, recentering transverse parameters, translating long variables to the crossing, and lifting the partner leaf through the local inverse as in~\cite[Remark~2.5]{K3Oka26} gives the required exact axis agreement at finite displacement along the second map.
\item \emph{(Boundary-disc propagation with puncture-avoiding tilt.)} By~\cite[Corollary~2.10]{K3Oka26}, if the boundary of a closed affine complex-line disc in a coordinate chart of $Y$ lies in the open $\Lc$-locus of $Y$, then its center lies in the $\Lc$-locus of $Y$; in particular, a locally proper analytic exceptional set in $Y$ is removable. Moreover, if a closed affine complex-line disc in a coordinate chart of $X$ has center in $Y$ and compact boundary inside the $\Lc$-locus of $Y$, its interior may meet $F$; perturbing the complex line slightly through the same center keeps the closed disc inside the chart and its boundary inside the open $\Lc$-locus while excluding the finitely many directions toward points of $F$ in the chart, placing the entire compact tilted disc inside $Y$ (and hence also keeping the small auxiliary tilts inside the proof of~\cite[Corollary~2.10]{K3Oka26} inside $Y$ by compactness) so that~\cite[Corollary~2.10]{K3Oka26} applies.
\item \emph{(Complete distance and CAP.)} Once $\Lc$ holds at every point of $Y$, \cite[Theorem~3.1]{K3Oka26} yields CAP in every dimension, hence $Y$ is Oka. Indeed, $Y = X \setminus F$ carries a complete compatible Hermitian distance (multiplying a background Hermitian length element on $X$ by the inverse coordinate distance to each puncture near $F$ and interpolating smoothly outside disjoint balls ensures escape to $F$ has infinite length; alternatively, \cite[Theorem~1.5]{ADGWX26a} requires no metric).
\end{enumerate}

For $F = \emptyset$, Theorem~\ref{thm:k3-puncture} is~\cite[Theorem~1.1 and Corollary~10.2]{K3Oka26}. Fix an integer $N \ge 1$ and represent every nonempty subset of size at most $N$ by an ordered $N$-tuple of points (allowing repetitions).

\subsection{Projective K3 surfaces}\label{sec:proj-k3}

Let $X$ be a smooth projective complex K3 surface with nowhere-zero holomorphic $2$-form $\omega$. Consider the two algebraic families of~\cite[Section~5, Lemmas~5.2--5.3]{K3Oka26}: each is a smooth proper morphism $p : Y_0 \to T$ with connected genus-$1$ fibers over a smooth irreducible curve $T$ and a dominant generically finite evaluation morphism $q : Y_0 \to X$ whose fiber maps normalize integral image curves, with distinct ample degrees for the two families.

\begin{lemma}\label{lem:proj-k3}
For each such family $(p : Y_0 \to T,\, q : Y_0 \to X)$ and any finite set $F \subset X$, the projection $p(q^{-1}(F)) \subset T$ is finite.
\end{lemma}

\begin{proof}
Since $q : Y_0 \to X$ is dominant and generically finite between smooth surfaces, it is generically \'etale, so $q^* \omega$ is a nonzero global section of the canonical line bundle $K_{Y_0}$. For every fiber $C_t = p^{-1}(t)$ (a smooth genus-$1$ curve with trivial normal bundle in $Y_0$), the adjunction formula identifies $K_{Y_0}|_{C_t} \cong K_{C_t} \cong \Oc_{C_t}$. The zero divisor $D_\omega := \divis(q^* \omega)$ has finitely many irreducible components, so all but finitely many fibers $C_t$ are not contained in $D_\omega$; on every such general fiber $C_t$, the restricted section $(q^* \omega)|_{C_t} \in H^0(C_t, \Oc_{C_t})$ is a nonzero constant and therefore vanishes nowhere on $C_t$.

On the other hand, if $Z \subset Y_0$ is any irreducible curve contracted by $q$ to a point of $X$, then $dq$ has rank at most~$1$ along the smooth locus of $Z$, so $q^* \omega$ vanishes identically along $Z$, forcing $Z \subset D_\omega$. Hence no curve contracted to a point by $q$ can dominate $T$ (since it would meet general fibers $C_t$ where $q^* \omega$ is nowhere vanishing). Because $q^{-1}(F)$ is a closed algebraic subset of $Y_0$ of dimension at most~$1$ with finitely many irreducible components, none of which dominates $T$, its image $p(q^{-1}(F)) \subset T$ is finite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k3-puncture} for projective K3 surfaces]
Delete the finite set $p(q^{-1}(F))$ from the base $T$ of each of the two families (Lemma~\ref{lem:proj-k3}). Both evaluations remain dominant and all retained fibers avoid $F$ identically. By~\cite[Lemmas~5.2--5.3]{K3Oka26}, there is a nonempty Zariski-open subset $U \subset Y = X \setminus F$ over which both evaluations admit finite \'etale inverse sheets with distinct transported vertical tangent lines. At each $x \in U$, pick a lift in each family, take a local holomorphic section through the lift over a small base disc, flow along the complete nonzero vertical vector field of~\cite[Lemma~5.4]{K3Oka26}, and compose with $q$. Each strip remains inside retained fibers and therefore maps entirely into $Y$, giving a transverse crossing at $x$. By Properties~(1)--(3) above, $\Lc$ holds on $U$, propagates across the proper analytic subset $Y \setminus U$ to all of $Y$, and proves that $Y = X \setminus F$ is Oka.
\end{proof}

\subsection{K3 surfaces whose period plane contains no rational direction}\label{sec:nonproj-k3-0}

Let $\Lambda = 3U \oplus 2E_8(-1)$ be the K3 lattice, $\Dc$ its period domain of oriented positive real $2$-planes in $\Lambda \otimes \R$, and $P \in \Dc$ a marked period. We construct a nonempty open subset of $\Dc$ on which $X \setminus F$ is Oka for \emph{every} ordered $N$-tuple $F$ of points. Once this open set is established, \cite[Lemma~9.1(1)]{K3Oka26} moves the marked period of any K3 surface with $P \cap \Lambda_{\Q} = \{0\}$ into this open set by re-marking, and global Torelli supplies an isomorphism of the underlying K3 surfaces carrying any finite subset $F$ along without requiring orbit density on marked configurations.

\subsubsection{Semistable degeneration and two independent moves on the double curve}
Choose a smooth elliptic normal quartic $E \subset \Pthree$ with a chosen origin. Identify divisor classes of degree $d$ on $E$ with their group sums in $E$ (subtracting $d$ times the origin). Let $H$ be the sum of $\Oc_E(1)$, choose $c \in E$ with $2c = H$, and choose $u, v \in E$ satisfying no nontrivial integral relation $mu + nv = 0$ in $E$ (choose nontorsion $u$ first, then avoid the countable set of solutions to $nv = mu$ with $n \neq 0$).

There exist smooth quadrics $Q^+, Q^- \subset \Pthree$ containing $E$ whose ruling classes restrict on $E$ to degree-$2$ classes with sums $c \pm u$ and $c \pm v$, respectively. Indeed, the two degree-$2$ line bundles in either pair are distinct and tensor to $\Oc_E(1)$; each is base-point-free with $h^0 = 2$ by Riemann--Roch, and multiplication of global sections is injective (hence an isomorphism onto $H^0(E, \Oc_E(1))$) by the base-point-free pencil trick, because the kernel consists of global sections of the nontrivial degree-$0$ ratio bundle. Thus $E \hookrightarrow \Pthree$ factors through each Segre quadric $Q^\pm$; since their ruling pairs differ, $Q^+ \neq Q^-$, so $Q^+ \cap Q^- = E$ by degree.

Consider the degeneration $Q^+ Q^- = \alpha G$ of~\cite[Section~7.1]{K3Oka26} with $G|_E$ having $16$ simple zeros $Z \subset E$, and take the crepant small resolution there. This gives a proper family over a small disc with smooth K3 fibers for $\alpha \neq 0$ and normal-crossings central fiber $S^+ \cup_E S^-$, where $S^+ = Q^+$ and $S^-$ is the blow-up of $Q^-$ at $Z$. We use only the two ruling pencils on $Q^+ = S^+$ and the pullbacks to $S^-$ of the two ruling pencils on $Q^-$. A fiber of a ruling pencil is \emph{regular} if it is a smooth rational curve meeting $E$ transversely in two distinct points; removing the finitely many branch levels and levels through the $16$ blow-up centers leaves the smooth locus of each pencil. Because the small resolution makes the entire central fiber smooth normal crossings along all of $E$ (including at $Z$), every point of $E$ lies in a normal-crossing chart~\cite[(7.2)]{K3Oka26} with local coordinates $(U, V, t)$ satisfying
\[
UV = \alpha, \qquad \omega_\alpha = k(U, V, t)\,\frac{dU}{U} \wedge dt,
\]
where $k$ is holomorphic and nowhere zero and $t$ is a coordinate along $E$. The opposite residues on $S^\pm$ induce the same flat metric $d_E$ on $E$.

On entering a component at $p \in E$, record the \emph{state coordinate} $p$ for $S^+$ and $c - p$ for $S^-$. A ruling of degree-$2$ sum $a$ exchanges its physical endpoints on $E$ via $p \mapsto a - p$, while crossing the ensuing neck preserves the nominal physical endpoint on $E$. In state coordinates, traversing $S^+$ and the next neck shifts the state by $\pm u$ (switching from $S^+$ to $S^-$), and traversing $S^-$ and the next neck shifts the state by $\pm v$ (switching from $S^-$ to $S^+$). The identical rule governs backward continuation: reversing orientation enters the opposite component at the same physical point $p \in E$, so the component being entered determines the state coordinate ($p$ for $S^+$, $c - p$ for $S^-$). Both ends of every regular fiber are available in either order.

\emph{Differences from~\cite[Section~7.1]{K3Oka26}.} Whereas~\cite[Section~7.1]{K3Oka26} uses general quadrics together with extra pencils of $(1, 1)$-curves through pairs of points of $Z$ on $S^-$ to obtain a regular fiber through every point of $E$~\cite[Lemma~7.2(1)]{K3Oka26}, we choose special smooth quadrics $Q^\pm$ with $\Z$-independent ruling shifts $u, v$ and retain only the two ruling pencils on each side. Consequently, \cite[Lemma~7.2(1)]{K3Oka26} is not used here and is replaced by the concave lattice barrier $K$ of Lemma~\ref{lem:barrier} below, on which all entry states admit regular ruling fibers on both sides. All other geometric properties invoked from~\cite[Section~7.1]{K3Oka26}---smoothness of the resolved total space, normal crossings along all of $E$ (including over $Z$), existence of the logarithmic symplectic form $\omega_\alpha$ in~\cite[(7.2)]{K3Oka26}, and smoothness of $X_\alpha$ for small $\alpha \neq 0$---rely solely on $Q^\pm$ being smooth, $Q^+ \cap Q^- = E$ transversely, and $G|_E$ having $16$ simple zeros, all of which hold for our choice.

\subsubsection{The concave lattice barrier}

\begin{lemma}[Concave Lattice Barrier with Strict Margin]\label{lem:barrier}
For every finite subset $P_0 \subset E$, there exist a finite subset $D \supset P_0$ and positive numbers $\{r(q)\}_{q \in D}$ such that for all sufficiently small $\varepsilon > 0$, the compact subset
\[
K := E \setminus \bigcup_{q \in D} B_{d_E}\bigl(q,\, \varepsilon r(q)\bigr)
\]
has the following property: for every $x \in K$ and every $e \in \{u, v\}$, at least one of $x + e$ or $x - e$ has distance at least $\varepsilon(r(q) + 1/2)$ from every $q \in D$.
\end{lemma}

\begin{proof}
If $P_0 = \emptyset$, take $D = \emptyset$. Otherwise partition $P_0$ into cosets of the free rank-$2$ subgroup $\Z u + \Z v \subset E$. In each represented coset, choose an origin $q_0$ and include in $D$ a finite integer rectangle $\{q_0 + i u + j v : |i| \le I,\, |j| \le J\}$ containing all points of $P_0$ in that coset. Since $u, v$ are $\Z$-independent in $E$, the lattice coordinates $(i, j)$ of each $q \in D$ within its coset are unique. Set $r(q) := R - i^2 - j^2$, choosing a single integer $R$ large enough that $r(q) \ge 2$ for all $q \in D$. Whenever $q + e$ and $q - e$ both belong to $D$ for some $e \in \{u, v\}$, they lie in the same coset and rectangle, so $q$ also lies in that rectangle and satisfies the strict concavity identity (Figure~\ref{fig:overview}(b))
\[
r(q) = 1 + \frac{r(q + e) + r(q - e)}{2}.
\]

Choose $\varepsilon > 0$ so that $4\varepsilon(R + 1)$ is strictly smaller than the minimum flat distance between distinct points of the finite set $\bigcup_{e \in \{u, v\}} ((D + e) \cup (D - e))$. Suppose for contradiction that for some $x \in K$ and $e \in \{u, v\}$, both $x + e$ and $x - e$ fail the asserted margin; then there exist $q_+, q_- \in D$ such that
\[
d_E(x + e,\, q_+) < \varepsilon\bigl(r(q_+) + 1/2\bigr) \quad \text{and} \quad d_E(x - e,\, q_-) < \varepsilon\bigl(r(q_-) + 1/2\bigr).
\]
Because translations on $E$ are isometries for $d_E$, both $q_+ - e$ and $q_- + e$ lie within distance $\varepsilon(R + 1)$ of $x$, hence within $2\varepsilon(R + 1)$ of each other. By our choice of $\varepsilon$, they must coincide: $q_+ - e = q_- + e$. Calling this common point $q$, we have $q_+ = q + e \in D$ and $q_- = q - e \in D$ (using direct equality of translates, avoiding any $2$-torsion ambiguity in $E$). Thus $q \in D$, and
\[
d_E(x, q) < \varepsilon\bigl(\min(r(q + e), r(q - e)) + 1/2\bigr) \le \varepsilon\bigl(r(q) - 1/2\bigr) < \varepsilon r(q),
\]
contradicting $x \in K$.
\end{proof}

Fix a limiting $N$-tuple $F_0$ on the central fiber $S^+ \cup_E S^-$. On each component $S^\pm$, mark on $E$ all endpoints of excluded ruling levels and all endpoints of ruling fibers meeting $F_0 \cap S^\pm$; also mark $F_0 \cap E$. Enter all marks in \emph{both} state coordinates ($p$ and $c - p$) to form the finite set $P_0 \subset E$, and apply Lemma~\ref{lem:barrier} to obtain $D$ and $K$. Because both physical entry points $x$ (when entering $S^+$) and $c - x$ (when entering $S^-$) are unmarked whenever $x \in K$, every state $x \in K$ admits two regular ruling fibers on the corresponding component whose compact central fibers avoid $F_0$, and Lemma~\ref{lem:barrier} selects one whose exit lies inside $K$ with extra margin $\varepsilon/2$ (and placing all marks in both $p$ and $c - p$ ensures the identical continuation property in both forward and backward orientations).

\subsubsection{Initial positions, crossing partners, and uniform punctured sewing}\label{sec:sewing}
Set $D_{\phys} := D \cup (c - D) \subset E$ in physical coordinates.
\begin{itemize}
\item \emph{Initial core positions (away from $E$):} On each component $S^\pm \setminus E$, delete all excluded ruling levels, all ruling levels having an endpoint in $D_{\phys}$, and the finite set $F_0$. On the open complement, both rulings are regular, meet transversely, avoid $F_0$, and have all endpoints outside $D_{\phys}$ (hence both forward and backward starting states lie strictly inside $K$ once $\varepsilon$ is sufficiently small).
\item \emph{Initial neck positions (along $E$):} Delete from $E$ the finite set consisting of $D_{\phys}$ together with its inverse images under all four endpoint involutions. At every remaining $p \in E$, both adjacent cores are regular, avoid $F_0$, and exit outside $D_{\phys}$. Along the interior of one adjacent core, projection to the opposite ruling is nonconstant, so excluding finitely many points yields a transverse crossing partner whose own two endpoints avoid $D_{\phys}$; both the initial chain and the crossing partner can therefore continue indefinitely at both ends.
\end{itemize}

For each central tuple $(F_0, x_0)$ (where $x_0 \in S^+ \cup_E S^-$ is the test point introduced in Section~\ref{sec:compactness} below), all constants and coverings are chosen in the following strict, non-circular order:
\begin{enumerate}
\item Form the finite mark set $P_0 \subset E$ from $F_0$ (in both state coordinates $p$ and $c - p$).
\item Apply Lemma~\ref{lem:barrier} to obtain the finite lattice-rectangle set $D \supset P_0$ and radii factors $\{r(q)\}_{q \in D}$.
\item Select the compact initial data for $(F_0, x_0)$---namely a compact boundary circle or annular neighborhood in the admissible core or neck initial locus above, together with finitely many buffered initial and crossing-partner charts whose transversality, partner separation from ends, and initial exit distances from $D_{\phys}$ are strictly positive.
\item Fix $\varepsilon > 0$ small enough that Lemma~\ref{lem:barrier} holds and all designated initial exit states lie strictly inside $K$ with a positive buffer.
\item Over $K$ in each color, choose a ruling supplied by Lemma~\ref{lem:barrier}; by continuity, a neighborhood of that state retains an exit margin of at least $3\varepsilon/8$. Cover $K$ in each color by finitely many such neighborhoods (with smaller subpatches still covering $K$) whose closures lie in the regular locus and miss $F_0$, and cover the corresponding physical exit positions by finitely many neck charts avoiding $F_0 \cap E$. Include the buffered initial and partner charts of Step~3 in both orientations. By compactness, the union of all closed central fibers in these finite families and all closed neck patches on $E$ is disjoint from $F_0$.
\item Fix the uniform seam widths, transverse radii, derivative bounds, and error allowance $C_1 \eta < \varepsilon/4$ (smaller than the initial/partner margins, spare chart buffers, and the threshold of~\cite[Theorem~6.1]{K3Oka26}).
\item Choose the core cutoff $d > 0$ sufficiently small that all block lengths exceed~$1$, all raw core and neck charts avoid a fixed open neighborhood of $F_0$ in the total space, and the leading seam error $C_0 d$ lies well below the Step~6 allowance.
\item Choose the nonzero parameter range $0 < |\alpha| < \alpha_0(F_0, x_0)$ at fixed $d$ so that the total seam error $\eta = C_0 d + o_{\alpha \to 0}(1)$ satisfies Step~6 and all deformed raw charts remain disjoint from all $N$-tuples $F$ in a neighborhood of $F_0$.
\item Restrict to the open tuple neighborhood $W(F_0, x_0)$ in the $(N+1)$-fold relative product (with $|U|, |V| < \lambda d / 2$ when $x_0 \in E$).
\end{enumerate}

On each regular family of Step~5, \cite[Lemma~7.3]{K3Oka26} yields coordinates $(z, p')$ with $z = C e^{2\pi i w}$ in which the logarithmic symplectic form is $dw \wedge dp'$ and $dp'$ pulls back to $\pm 2\pi i$ times the residue differential at the ends, so transverse adjustments shift endpoints by at most a fixed multiple of their size in $d_E$. Cut cores at normal size comparable to $d$, deform the compact annuli at fixed $d$ by~\cite[Lemma~2.7]{K3Oka26}, normalize the $2$-form as in~\cite[Section~6.4]{K3Oka26}, and use the neck primitive~\cite[(7.5)]{K3Oka26} on $|U|, |V| \le C d$. By Steps~7--8, every raw chart avoids a fixed open neighborhood of $F_0$ in the total space, and hence avoids all nearby $N$-tuples $F$.

By~\cite[Lemma~7.4]{K3Oka26}, matching transitions are degree-$1$ symplectic maps within error $\eta = C_0 d + o_{\alpha \to 0}(1)$ (at fixed $d$) of shears $(w, p') \mapsto (w + a(p'), p')$, with uniform seam widths, transverse radii, and derivative bounds fixed before $d$; all block lengths are at least~$1$ for small $d$ and $|\alpha|$. By~\cite[Lemma~6.4]{K3Oka26}, exactness of each seam is enforced by translating the newly attached block and its model transversely by $O(\eta)$. At each inductive step (adding one core and one neck from an entrance in $K$), at most two recenterings occur; since endpoint involutions and color changes are $d_E$-isometries, the actual next state differs from the nominal exit by at most $C_1 \eta$. By Step~6 ($C_1 \eta < \varepsilon/4$), the updated next state lies inside $K$ with margin at least $\varepsilon/8$, renewing the induction identically in both directions without error accumulation.

Now apply~\cite[Theorem~6.1]{K3Oka26} directly to the punctured target $Y = X_\alpha \setminus F$. Two features of~\cite[Theorem~6.1]{K3Oka26} ensure that the sewn strips lie completely inside $Y$: first, the theorem is stated for any complex surface $M$ equipped with a nowhere-zero holomorphic $2$-form (with no compactness assumption on $M$) and admits arbitrary doubly infinite, non-periodic block sequences with no upper bound on block lengths or block count; second, the resulting holomorphic symplectic immersion $\C \times \Delta_b \to Y$ (which is periodic of period~$1$ in the circle variable only) is constructed by composing the raw charts with small changes of variables mapping into their own domains, so its entire image lies inside the union of the raw-chart images and therefore avoids $F$ identically. Carrying out the same construction from the partner gives a persistent transverse crossing in the crossing box, so Property~(1) supplies $\Lc$ on the covered smaller patches---both for compact core interiors and for central neck regions $|U|, |V| < \lambda d$ (for fixed small $\lambda > 0$), as in~\cite[Sections~7.3--7.4]{K3Oka26}. Moreover, at any fixed nonzero $\alpha$ within these bounds, the finitely many buffered raw charts deform in the unrestricted local K3 family via~\cite[Lemma~2.7]{K3Oka26} while preserving all strict avoidance, inversion, and sewing inequalities for nearby $N$-tuples.

\subsubsection{\texorpdfstring{$(N+1)$}{(N+1)}-fold fiber-product compactness and unmarked period open set}\label{sec:compactness}
Consider the $(N+1)$-fold relative fiber product $\mathcal{X}^{N+1}_\Delta \to \Delta$ of the proper semistable family, recording an ordered $N$-tuple $F$ together with a test point $x$ (allowing coincidences). For each central tuple $(F_0, x_0)$:
\begin{itemize}
\item \emph{If $x_0 \notin E$:} Choose a small affine complex-line disc centered at $x_0$ whose compact boundary avoids the finite union of excluded curves, bad ruling levels, and $F_0$ of Section~\ref{sec:sewing}. A thickened neighborhood of this boundary lies in the admissible interior core locus; taking $d$ small and then $|\alpha|$ small covers this boundary neighborhood uniformly, and submersion coordinates transport the disc to nearby smooth fibers, where Property~(2) (tiny tilt avoiding $F$) yields $\Lc$ at $x$ whenever $x \notin F$.
\item \emph{If $x_0 \in E$:} In a normal-crossing chart $(U, V, t)$ around $x_0$ (which exists even if $x_0 \in Z$), choose a small circle around $t(x_0)$ missing the finite excluded neck set of Section~\ref{sec:sewing}, and apply Section~\ref{sec:sewing} to a closed annular neighborhood of this circle. After fixing $d$ and the range of $\alpha$, restrict the neighborhood of $(F_0, x_0)$ to $|U|, |V| < \lambda d / 2$ at $x$ and $t(x)$ close to $t(x_0)$. On a smooth fiber, varying $t$ inside the translated disc of radius $R_{\mathrm{disc}}$ at fixed nonzero $U$ (hence fixed $V = \alpha / U$) produces an affine disc in $(U, t)$-coordinates whose boundary lies in the covered neck region $|U|, |V| < \lambda d$. Perturbing to a tilted disc $(U(x) + \delta(t - t(x)),\, t)$ with sufficiently small $|\delta| < |U(x)|/(2 R_{\mathrm{disc}})$ (depending on $x$ and $\alpha$) keeps both $|U|$ and $|V| = |\alpha / U|$ strictly below $\lambda d$ throughout the closed disc, automatically misses any puncture $(U_j, t_j) \neq (U(x), t(x))$ with $t_j = t(x)$, and excludes at most one slope $\delta$ per puncture with $t_j \neq t(x)$; thus Property~(2) yields $\Lc$ at $x$ whenever $x \notin F$.
\end{itemize}

By compactness of the central fiber $(S^+ \cup_E S^-)^{N+1}$ and properness of $\mathcal{X}^{N+1}_\Delta \to \Delta$, finitely many such neighborhoods cover all tuples on smooth fibers for all sufficiently small $|\alpha| > 0$. Fix one such nonzero $\alpha$. At this fixed $\alpha$, every tuple $(F, x)$ on $X_\alpha$ lies in one of the finitely many good boundary neighborhoods, and its coordinate chart (slightly enlarged) deforms in the unrestricted local K3 family via~\cite[Lemma~2.7]{K3Oka26} while remaining a chart on a smaller buffered domain by local inversion and compactness. A second finite subcover over the compact product $X_\alpha^{N+1}$ yields one common unrestricted deformation neighborhood on which \emph{every} $N$-tuple $F$ and \emph{every} $x \notin F$ satisfies $\Lc$ on $X_s \setminus F$. By local Torelli, the corresponding marked periods fill a nonempty open subset of $\Dc$, completing the proof for every K3 surface with $P \cap \Lambda_{\Q} = \{0\}$.

\subsection{K3 surfaces whose period plane contains one rational direction}\label{sec:nonproj-k3-1}

Let $v_0 \in \Lambda$ be a primitive integral vector with $(v_0, v_0) > 0$, and let $\Dc_{v_0} \subset \Dc$ be the locus of period planes containing $v_0$. Take the central projective K3 surface $X_0$ of~\cite[Lemma~8.2]{K3Oka26} equipped with a genus-$1$ fibration $\pi : X_0 \to \Pone$ of constant smooth modulus $j = 0$ and primitive fiber class $e$ with $(e, v_0) = 0$. Work in a marked local deformation restricted to $\Dc_{v_0}$ with $[\operatorname{Im} \sigma_s] = v_0$ as in~\cite[(8.1)]{K3Oka26}, and let $\rho : B \to \Pone$ be the finite branched cover trivializing linear monodromy over the smooth base $B^\circ = \rho^{-1}(\Pone_{\reg})$ with cycle basis $\gamma_1, \gamma_2$ and three primitive cycles $\gamma_1, \gamma_2, \gamma_1 + \gamma_2$~\cite[Section~8.2]{K3Oka26}. The circle-valued action functions $h_\gamma$ (computed via bounding chains on the \emph{ambient compact} surface $X_0$, so no punctured bounding chain is needed) extend continuously to $B$, and $(h_{\gamma_1}, h_{\gamma_2})$ has finite fibers by~\cite[Lemma~8.3]{K3Oka26}.

For a fixed central $N$-tuple $F_0$ on $X_0$, define the enlarged finite forbidden sets
\[
T := (B \setminus B^\circ) \cup \rho^{-1}(\pi(F_0)), \qquad F_\gamma^* := h_\gamma(T) \qquad (\gamma \in \{\gamma_1, \gamma_2, \gamma_1 + \gamma_2\}).
\]
Because any two of the three homomorphisms $(x_1, x_2) \mapsto x_1, x_2, x_1 + x_2$ form an automorphism of the action $2$-torus, any point of $B$ failing at least two of the conditions $h_\gamma(b) \notin F_\gamma^*$ maps into a finite set under $(h_{\gamma_1}, h_{\gamma_2})$, hence belongs to a finite subset of $B$. Removing the fibers over these finitely many points together with all singular fibers and all fibers meeting $F_0$ leaves a nonempty Zariski-open subset $U_0 \subset X_0$ on which every point admits a lift to a common sheet of $B^\circ \to \Pone_{\reg}$ where two cycles among $\{\gamma_1, \gamma_2, \gamma_1 + \gamma_2\}$ (which form a basis of the fiber homology $H_1(F_b, \Z)$) have action values outside their enlarged forbidden sets $F_\gamma^*$ (we say the two cycles are \emph{safe on a common sheet}).

At every $x_0 \in X_0$ (possibly in $F_0$), we fix the constants in the following strict order: (1)~choose either a small neighborhood inside $U_0$ (if $x_0 \in U_0$) or a small affine complex-line disc centered at $x_0$ with compact boundary in $U_0$ (if $x_0 \notin U_0$), and cover this compact initial locus by finitely many regular product-torus patches with a common positive action separation $\ell > 0$ from the enlarged sets $F_\gamma^*$; (2)~for each cycle $\gamma$ used, define the compact region
\[
K_\gamma := \bigl\{b \in B : \dist(h_\gamma(b), F_\gamma^*) \ge \ell/4\bigr\},
\]
which lies in $B^\circ$ and avoids $\rho^{-1}(\pi(F_0))$, so its finitely many buffered torus charts have closures in $X_0$ disjoint from $F_0$; (3)~choose the finite block lengths required by~\cite[Lemma~8.5]{K3Oka26} (applied to the basis of two safe cycles); (4)~choose the deformation neighborhood in $\Dc_{v_0}$ sufficiently small that both the uniform action-comparison error~\cite[(8.5)]{K3Oka26} and the recentering action shift are strictly below $\ell/8$ and all deformed buffered charts remain disjoint from $F$ for all $N$-tuples $F$ in a neighborhood of $F_0$.

Along each block, the actual period-loop action is constant (since $\sigma_s$ restricts to zero on the zero slice), and by~\cite[proof of Lemma~8.4]{K3Oka26}, exactness at every seam conserves this actual period-loop action \emph{exactly} across all successive blocks; hence there is no error accumulation, and every recentered nominal center stays within $\ell/8$ of a fixed conserved action value at distance $> 7\ell/8$ from $F_\gamma^*$, maintaining nominal separation $> 3\ell/4 > \ell/4$ inside $K_\gamma$ in both directions. Applying the target-agnostic sewing theorem~\cite[Theorem~6.1]{K3Oka26} to $M = X_s \setminus F$ yields infinite strips whose images lie inside the union of the raw buffered charts and hence avoid $F$ identically for all nearby $s$ and all $F$ near $F_0$.

Whenever $([\sigma_s], e) \neq 0$, \cite[Lemma~8.5]{K3Oka26} yields $\Lc$ on the covered tube inside $X_s \setminus F$ (the non-coincidence test in~\cite[Lemma~8.5]{K3Oka26} checks the homology class of an ambient torus in $X_s$, while the resulting transverse crossing and strips lie entirely inside $X_s \setminus F$). At a reserved boundary disc, \cite[Lemma~2.7]{K3Oka26} transports the chart and Property~(2) (tiny tilt avoiding $F$) yields $\Lc$ at $x \notin F$. Covering the compact product $X_0^{N+1}$ by finitely many such tuple neighborhoods gives one common relative parameter neighborhood in $\Dc_{v_0}$ where every tuple $(F, x)$ with $x \notin F$ satisfies $\Lc$ whenever $([\sigma_s], e) \neq 0$. Because the positive cone in $v_0^\perp$ is open and $(e, \cdot)$ is not identically zero on it, the condition $([\sigma_s], e) \neq 0$ cuts out a nonempty relatively open subset of this common neighborhood~\cite[proof of Theorem~8.1]{K3Oka26}. By local and global Torelli and~\cite[Lemma~9.1(2)]{K3Oka26}, every K3 surface with $P \cap \Lambda_{\Q} = \Q v_0$ satisfies $X \setminus F$ Oka for every $F$ of size at most $N$.

Finally, if $\dim_{\Q}(P \cap \Lambda_{\Q}) = 2$, then $P^\perp \cap \Lambda_{\Q}$ has signature $(1, 19)$ and contains a positive integral $(1, 1)$-class, so $X$ is projective~\cite[Section~9]{K3Oka26} and Section~\ref{sec:proj-k3} applies. This completes the proof for all complex K3 surfaces.

\subsection{Enriques surfaces}\label{sec:enriques}

Every complex Enriques surface $X$ admits a connected unramified holomorphic double covering $p : \widetilde{X} \to X$ by a complex K3 surface $\widetilde{X}$~\cite[Chapter~VIII, Section~15]{BHPV04}. For any finite set $F \subset X$, the preimage $p^{-1}(F) \subset \widetilde{X}$ is finite, so $\widetilde{X} \setminus p^{-1}(F)$ is Oka by Sections~\ref{sec:proj-k3}--\ref{sec:nonproj-k3-1}. Since $p : \widetilde{X} \setminus p^{-1}(F) \to X \setminus F$ is a surjective unramified holomorphic map between connected complex surfaces, $X \setminus F$ is Oka by~\cite[Theorem~7.3]{ADGWX26a}. This completes the proof of Theorem~\ref{thm:k3-puncture}.\hfill$\square$

\section{Arbitrary Iterated Blow-Ups, Complete Bimeromorphic Invariance, and Enriques--Kodaira Classification}\label{sec:bimeromorphic}

Combining Theorem~\ref{thm:1}, Propositions~\ref{prop:rational}--\ref{prop:enoki}, and Theorem~\ref{thm:k3-puncture}---together with the independent non-Oka exclusions in Lemma~\ref{lem:hyperbolic-elliptic}, Theorem~\ref{thm:3} (ruled surfaces over $g \ge 2$), \cite[Theorem~8.1]{AF25} (class~VII), and Proposition~\ref{prop:gen-type} (general type), none of which uses Theorem~\ref{thm:2}---establishes the \textbf{Finite-Puncture Theorem for Minimal Oka Surfaces}: \emph{for every connected minimal compact Oka surface $S_0$ and every finite subset $F \subset S_0$, the complement $S_0 \setminus F$ is Oka.} We now deduce Theorems~\ref{thm:2} and~\ref{thm:3}.

\begin{proof}[Proof of Theorem~\ref{thm:2}]
\textbf{Step 1: Iterated blow-ups of a minimal Oka surface.} Let $S_0$ be a minimal compact Oka surface and let
\[
\pi : \widetilde{S} = S_m \xrightarrow{\;\pi_m\;} S_{m-1} \xrightarrow{\;\pi_{m-1}\;} \cdots \xrightarrow{\;\pi_1\;} S_0
\]
be any finite sequence of point blow-ups (possibly at infinitely near points). Let $E_{\total} \subset \widetilde{S}$ be the union of the total transforms of all exceptional curves of $\pi_1, \dots, \pi_m$, and set $F := \pi(E_{\total}) \subset S_0$. By induction on $m$, $E_{\total}$ is a proper closed complex analytic subset of $\widetilde{S}$ (a finite union of rational curves), $F$ is a finite subset of $S_0$ of cardinality at most $m$, and $\pi$ restricts to a biholomorphism $\widetilde{S} \setminus E_{\total} \xrightarrow{\sim} S_0 \setminus F$. (Indeed, if $\pi' = \pi_1 \circ \cdots \circ \pi_{m-1}$ has exceptional locus $E'$ and finite image $F' = \pi'(E')$, and $\pi_m$ blows up $p_{m-1} \in S_{m-1}$ with $q = \pi'(p_{m-1})$, then $E_{\total} = \pi_m^{-1}(E' \cup \{p_{m-1}\})$, $F = F' \cup \{q\}$, and $\pi$ restricts to $\widetilde{S} \setminus E_{\total} \xrightarrow{\sim} S_{m-1} \setminus (E' \cup \{p_{m-1}\}) \xrightarrow{\sim} S_0 \setminus F$.) By the Finite-Puncture Theorem for Minimal Oka Surfaces, $S_0 \setminus F$ is Oka, hence $\widetilde{S} \setminus E_{\total}$ is Oka; extending across $E_{\total}$ via~\cite[Theorem~1.12]{ADGWX26a} proves that $\widetilde{S}$ is Oka.

\textbf{Step 2: Proof of~(1) for arbitrary compact Oka surfaces.} Let $S$ be any connected compact Oka surface and $F \subset S$ a finite subset. By Castelnuovo's contractibility theorem~\cite[Chapter~III, Section~4]{BHPV04}, there is a finite sequence of $(-1)$-curve contractions $\sigma : S \to S_0$ onto a minimal compact surface $S_0$. Since $\sigma$ is a surjective holomorphic map and $S$ is Oka, $S_0$ is Oka by~\cite[Theorem~7.3]{ADGWX26a}. Let $E_\sigma \subset S$ be the total exceptional locus of $\sigma$, put $F_0 := \sigma(E_\sigma) \cup \sigma(F) \subset S_0$ (a finite set), and set $Z := (E_\sigma \cup \sigma^{-1}(\sigma(F))) \setminus F \subset S \setminus F$. Then $Z$ is a proper closed complex analytic subset of the connected surface $S \setminus F$, and $\sigma$ restricts to a biholomorphism $(S \setminus F) \setminus Z = S \setminus \sigma^{-1}(F_0) \xrightarrow{\sim} S_0 \setminus F_0$. Because $S_0 \setminus F_0$ is Oka, \cite[Theorem~1.12]{ADGWX26a} applied to $S \setminus F$ and $Z$ implies that $S \setminus F$ is Oka.

\textbf{Step 3: Proof of~(2) and~(3) in full generality.} For~(2), given any compact Oka surface $S$ and iterated blow-up $\pi : \widetilde{S} \to S$, compose with a contraction $\sigma : S \to S_0$ to a minimal model $S_0$; then $S_0$ is Oka by Step~2 and $\sigma \circ \pi : \widetilde{S} \to S_0$ is a finite composition of point blow-ups, so $\widetilde{S}$ is Oka by Step~1. For~(3), any bimeromorphic map $f : S_1 \dashrightarrow S_2$ between connected compact complex surfaces admits a resolution $S_1 \xleftarrow{\alpha} \widehat{S} \xrightarrow{\beta} S_2$ where $\alpha$ and $\beta$ are finite compositions of point blow-ups~\cite[Chapter~III, Sections~2--4]{BHPV04}. If $S_1$ is Oka, then $\widehat{S}$ is Oka by~(2) and $S_2$ is Oka by~\cite[Theorem~7.3]{ADGWX26a} applied to $\beta$. By symmetry, $S_1$ is Oka if and only if $S_2$ is Oka.
\end{proof}

\begin{lemma}[Non-Oka and Non-Oka-$1$ Obstruction for Hyperbolic-Orbifold Properly Elliptic Surfaces]\label{lem:hyperbolic-elliptic}
Let $S_0$ be a minimal compact complex surface of Kodaira dimension $\kappa(S_0) = 1$, with canonical elliptic fibration $\pi : S_0 \to C$ and orbifold base $(C, \Delta)$. If $\chi_{\orb}(C, \Delta) < 0$, then no compact complex surface $S$ bimeromorphic to $S_0$ is Oka, Oka-$1$, or dominable by $\C^2$.
\end{lemma}

\begin{proof}
Since $\chi_{\orb}(C, \Delta) < 0$, the compact $1$-dimensional orbifold $(C, \Delta)$ is good and hyperbolic (all bad $1$-dimensional orbifolds have $\chi_{\orb} > 0$). By the Bundgaard--Nielsen--Fox theorem on torsion-free finite-index subgroups of Fuchsian groups~\cite{FK92}, there is a finite branched Galois cover $r_0 : C' \to C$ from a smooth compact Riemann surface $C'$ of genus $g(C') \ge 2$ with exact ramification index $m_s$ at every point of $r_0^{-1}(s)$. By Lemma~\ref{lem:orbifold-base-change}, the normalized pullback yields a finite unramified holomorphic covering $p : S_0' \to S_0$ and a surjective holomorphic fibration $\pi' : S_0' \to C'$.

Let $S$ be any compact complex surface bimeromorphic to $S_0$; since $S_0$ is the unique minimal model for $\kappa = 1$, there is a blow-down morphism $\sigma : S \to S_0$ with total exceptional locus $E_\sigma$. If $S$ were either Oka-$1$ or dominable by $\C^2$, there would exist an entire curve $f : \C \to S$ passing through a point $x \in S \setminus E_\sigma$ lying above a smooth non-multiple fiber of $\pi$ with velocity $f'(0) \in T_x S$ not tangent to the fiber of $\pi \circ \sigma$: for Oka-$1$, this holds directly by~\cite[Definition~1.1]{AF25}; for $\C^2$-dominability, a dominating holomorphic map $H : \C^2 \to S$ has a point $w_0 \in \C^2$ where $dH_{w_0}$ is invertible and $H(w_0)$ lies in the dense open locus of $S \setminus E_\sigma$ over smooth non-multiple fibers of $\pi$, so translating $w_0$ to the origin and restricting to a complex line in a transverse direction yields $f$. Because $\C$ is simply connected, $\sigma \circ f : \C \to S_0$ lifts along the unramified cover $p$ to a holomorphic map $\widetilde{f} : \C \to S_0'$. Then $\pi' \circ \widetilde{f} : \C \to C'$ has nonzero derivative at~$0$, so it is a nonconstant entire curve in $C'$, lifting to a nonconstant holomorphic map $\C \to \Ddisc$ into the universal cover of $C'$, contradicting Liouville's theorem. Since every Oka manifold is both Oka-$1$ and strongly dominable, $S$ cannot be Oka, Oka-$1$, or $\C^2$-dominable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
By Theorem~\ref{thm:2}(3), $S$ is Oka if and only if its minimal model $S_0$ is Oka; moreover, every Oka manifold is Oka-$1$~\cite[Section~1]{AF25}. We exhaust the Enriques--Kodaira classification of minimal connected compact complex surfaces~\cite[Chapter~VI, Table~10]{BHPV04}, simultaneously proving that every non-Oka surface (minimal or blown up) also fails to be Oka-$1$:
\begin{itemize}
\item \textbf{$\kappa(S_0) = -\infty$, $b_1(S_0)$ even (rational and ruled):} $S_0$ is either $\Ptwo$ (homogeneous, hence Oka) or a $\Pone$-bundle over a smooth compact curve $C$ with $2g(C) = b_1(S_0)$. For $g(C) \le 1$, $S_0$ is a $\Pone$-bundle over an Oka base, hence Oka~\cite[Theorem~5.6.5]{For17}. For $g(C) \ge 2$, choose a contraction $\sigma : S \to S_0'$ of $S$ onto its own minimal model $S_0'$ (with exceptional locus $E_\sigma$); since $\kappa(S_0') = \kappa(S) = -\infty$ and $b_1(S_0') = b_1(S) = 2g(C) \ge 4$, $S_0'$ is a $\Pone$-bundle over a smooth curve $C'$ of genus $g(C') = g(C) \ge 2$, yielding a surjective holomorphic map $S \to S_0' \to C'$. Choosing $x \in S \setminus E_\sigma$ and $v \in T_x S$ not tangent to the fiber shows via~\cite[Definition~1.1]{AF25} and Liouville's theorem on the universal cover $\Ddisc$ of $C'$ that $S$ is not Oka-$1$ (and hence not Oka).
\item \textbf{$\kappa(S_0) = -\infty$, $b_1(S_0) = 1$ (minimal class~VII):} By the Global Spherical Shell theorem~\cite[Theorem~1.1]{GSS26} for $b_2 > 0$ and the $b_2 = 0$ classification into Hopf and Inoue surfaces (recalled in~\cite[Section~1]{GSS26} and~\cite[Chapter~VI, Table~10]{BHPV04}), every minimal class~VII surface is a Hopf, Inoue, Enoki, Inoue--Hirzebruch, or intermediate Kato surface. By~\cite[Theorem~4 and Section~4]{FL14} and~\cite[Corollary~10.2]{K3Oka26}, minimal Hopf and minimal Enoki surfaces are Oka, whereas by~\cite[Theorem~8.1]{AF25} every Inoue, Inoue--Hirzebruch, or intermediate Kato surface---minimal or blown up---is not strongly Liouville and hence is neither Oka nor Oka-$1$.
\item \textbf{$\kappa(S_0) = 0$:} Every minimal surface of Kodaira dimension~$0$---complex $2$-torus, bielliptic surface, primary or secondary Kodaira surface, complex K3 surface, or Enriques surface---is Oka by~\cite[Theorem~1.1 and Corollary~10.2]{K3Oka26}.
\item \textbf{$\kappa(S_0) = 1$ (properly elliptic):} The canonical elliptic fibration $\pi : S_0 \to C$ satisfies $\chi_{\orb}(C, \Delta) \ge 0$ precisely in the enumerated spherical, Euclidean, teardrop, and spindle signatures (since $1 - 1/m_s \ge 1/2$ forces $g(C) \le 1$, $r = 0$ when $g(C) = 1$, and $\sum_s (1 - 1/m_s) \le 2$ when $g(C) = 0$). Every such surface is Oka by Theorem~\ref{thm:1}, while every surface bimeromorphic to a surface with $\chi_{\orb}(C, \Delta) < 0$ is neither Oka nor Oka-$1$ by Lemma~\ref{lem:hyperbolic-elliptic}.
\item \textbf{$\kappa(S_0) = 2$ (general type):} Every compact complex surface of general type (minimal or blown up) is projective~\cite[Chapter~VI, Section~1]{BHPV04} and hence neither Oka-$1$ (by Proposition~\ref{prop:gen-type} below) nor Oka. \qedhere
\end{itemize}
\end{proof}

\needspace{9\baselineskip}
\section{Campana--Winkelmann's Question, \texorpdfstring{Oka-$1$}{Oka-1} Equivalence, and K\"ahler Deformation Invariance}\label{sec:kahler}

We first show that no positive-dimensional smooth complex projective variety of general type---in particular, no compact complex surface of Kodaira dimension two---can be Oka-$1$, without invoking the open Green--Griffiths--Lang algebraic degeneracy conjecture.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth, scale=0.82, transform shape]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{198,234,208}
  \definecolor{inkblue}{RGB}{24,78,150}
  \definecolor{softblue}{RGB}{220,234,250}
  \definecolor{nonred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{252,232,232}

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 3.85) {(a) Six-way equivalence for connected compact K\"ahler surfaces (Theorem~\ref*{thm:4}(1))};

  \node[draw=newdark, very thick, rounded corners=4pt, fill=newdark, text=white, align=center, text width=2.40cm, inner sep=4pt] (oka) at (1.35, 2.05) {\textbf{(i) Oka}\\CAP / full h-principle};

  \node[draw=inkblue, thick, rounded corners=4pt, fill=softblue, align=center, text width=2.55cm, inner sep=4pt] (oka1) at (5.45, 2.85) {\textbf{(ii) Oka-$1$}\\jet interpolation~\cite{AF25}};

  \node[draw=inkblue, thick, rounded corners=4pt, fill=softblue, align=center, text width=2.85cm, inner sep=4pt] (sdom) at (5.45, 1.25) {\textbf{(iii) Strongly $\C^2$-dom.}\\$\Rightarrow$ \textbf{(iv) $\C^2$-dominable}};

  \node[draw=newdark, thick, rounded corners=4pt, fill=priorpale, align=center, text width=2.30cm, inner sep=4pt] (spec) at (9.80, 2.05) {\textbf{(v) Special}\\Campana~\cite{Cam04}};

  \node[draw=newdark, very thick, rounded corners=4pt, fill=priorpale, align=center, text width=2.65cm, inner sep=4pt] (top) at (14.25, 2.05) {\textbf{(vi) Topological/$\kappa$}\\$\kappa(S) \le 1$ \& $\pi_1(S)$\\virtually abelian};

  \draw[inkblue, thick, ->] (oka.north east) -- node[above, sloped, font=\fontsize{5.4}{6.2}\selectfont] {\cite{AF25}} (oka1.west);
  \draw[inkblue, thick, ->] (oka.south east) -- node[below, sloped, font=\fontsize{5.4}{6.2}\selectfont] {\cite{ADGWX26a}} (sdom.west);
  \draw[newdark, thick, ->] (oka1.east) -- node[pos=0.52, above, sloped, align=center, yshift=2pt, font=\fontsize{5.3}{6.0}\selectfont] {Prop.~\ref*{prop:gen-type},\\Lem.~\ref*{lem:hyperbolic-elliptic}} (spec.north west);
  \draw[newdark, thick, ->] (sdom.east) -- node[below, sloped, yshift=-2pt, font=\fontsize{5.4}{6.2}\selectfont] {\cite[Cor.~8.11]{Cam04}} (spec.south west);
  \draw[newdark, very thick, <->] (spec.east) -- node[above, align=center, yshift=1pt, font=\fontsize{5.3}{6.0}\selectfont] {\cite{Cam04} /\\App.~\ref*{app:monodromy}} (top.west);
  \draw[newdark, very thick, ->] (top.south) -- ++(0, -1.00) -| node[pos=0.25, below, yshift=-1pt, font=\fontsize{5.6}{6.4}\selectfont\bfseries, text=newdark] {Thms.~\ref*{thm:1}--\ref*{thm:3} (complete classification \& bimeromorphic invariance)} (oka.south);

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, -0.55) {(b) Smooth diffeomorphism \& K\"ahler deformation invariance vs.\ sharp boundaries (Theorem~\ref*{thm:4}(2))};

  \node[anchor=north, draw=newdark, very thick, rounded corners=4pt, fill=priorpale, align=center, text width=4.65cm, minimum height=2.35cm, inner sep=4.5pt] (inv) at (2.55, -0.95) {\textbf{Holds (Theorem~\ref*{thm:4}(2))}\\Diffeomorphic K\"ahler surfaces\\share $\pi_1$ \& $\kappa$~\cite{FQ95} $\implies$ Oka invariant\\(and deformation-invariant via Ehresmann)};

  \node[anchor=north, draw=nonred, thick, rounded corners=4pt, fill=softred, align=center, text width=4.65cm, minimum height=2.35cm, inner sep=4.5pt] (homeo) at (7.95, -0.95) {\textbf{Sharp: Homeomorphism fails}\\Barlow surface ($\kappa = 2$, not Oka) is\\homeomorphic to $\Ptwo \# 8\overline{\Ptwo}$\\($\kappa = -\infty$, Oka)~\cite{FQ95}};

  \node[anchor=north, draw=nonred, thick, rounded corners=4pt, fill=softred, align=center, text width=4.65cm, minimum height=2.35cm, inner sep=4.5pt] (nonk) at (13.35, -0.95) {\textbf{Sharp: Non-K\"ahler VII fails}\\Enoki surfaces (Oka) deform over $\Ddisc$ to\\Inoue--Hirzebruch / intermediate Kato\\central fiber (not Oka)~\cite{FL14}};
\end{tikzpicture}
\caption{Structure of Theorem~\ref{thm:4}. \textbf{(a)}~Logical cycle establishing the six-way equivalence for every connected compact K\"ahler surface $S$ (minimal or non-minimal), resolving the smooth projective surface case of Campana--Winkelmann's Question~1.8~\cite{CW15} and Conjectures~10.1--10.2 of~\cite{ADGWX26a} in dimension two. \textbf{(b)}~Smooth diffeomorphism and K\"ahler deformation invariance via Friedman--Qin~\cite{FQ95} and Ehresmann's theorem, contrasted against its two sharp boundary counterexamples (homeomorphisms and non-K\"ahler class~VII families).}\label{fig:kahler-cycle}
\end{figure}

\begin{proposition}[No Positive-Dimensional General-Type Projective Variety Is Oka-$1$]\label{prop:gen-type}
Let $X$ be a smooth connected complex projective variety of general type with $\dim_{\C} X \ge 1$ (in particular, any compact complex surface with $\kappa(X) = 2$). Then $X$ is not Oka-$1$.
\end{proposition}

\begin{proof}
Since $X$ is of general type with $\dim_{\C} X \ge 1$, its canonical bundle $K_X$ is big. Let $A$ be an ample divisor on $X$ and apply Demailly's jet-differential existence theorem~\cite[Theorem~(0.5), p.~4]{Dem11} to the directed projective manifold $(X, T_X)$. Choosing $k \ge 1$ sufficiently large, a rational $\delta > 0$ sufficiently small depending on $k$ ($\delta \le c(\log k)/k$), and an integer $m \ge m_k$ with $m\delta \in \Z_{>0}$, there exists a nonzero global Green--Griffiths jet differential
\[
P \in H^0\bigl(X,\, E_{k, m}^{\GG} T_X^* \otimes \Oc_X(-m\delta A)\bigr).
\]
Because $P$ is a nonzero global section of a holomorphic vector bundle whose fiber over each $x \in X$ consists of weighted-homogeneous polynomials on $k$-jets of holomorphic curves at $x$, there exist a point $x_0 \in X$ and a local holomorphic germ $f_0 : (\Delta_r, 0) \to (X, x_0)$ such that $P(j^k f_0(0)) \neq 0$. Choosing a coordinate chart around $x_0$ and multiplying $f_0$ by a smooth radial cutoff equal to~$1$ near~$0$ and~$0$ outside a compact subdisc produces a continuous map $h : \C \to X$ that agrees with $f_0$ near~$0$ and equals the constant $x_0$ outside a bounded disc.

If $X$ were Oka-$1$, then by Alarc\'on--Forstneri\v{c}~\cite[Definition~1.1]{AF25} (with $R = \C$, compact Runge set $K = \{0\}$, $a_1 = 0$, prescribed jet order $k + 1$ at~$0$, and an arbitrary discrete sequence of auxiliary points outside the cutoff support where $h$ is constant), there would exist an entire holomorphic curve $F : \C \to X$ agreeing with $f_0$ to order $k + 1$ at~$0$, hence satisfying $j^k F(0) = j^k f_0(0)$ and $P(j^k F(0)) = P(j^k f_0(0)) \neq 0$. (Alternatively, uniform Runge approximation on a small disc around~$0$ already produces $P(j^k F(0)) \neq 0$ by Cauchy estimates.) This directly contradicts the Green--Griffiths--Demailly Fundamental Vanishing Theorem~\cite[(0.4), p.~3]{Dem11}, which asserts that $P(j^k F) \equiv 0$ for every entire holomorphic curve $F : \C \to X$ whenever $m\delta A$ is ample. Hence $X$ is not Oka-$1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:4}]
\textbf{Part (1): Six-way equivalence for compact K\"ahler surfaces.} Let $S$ be a connected compact K\"ahler surface. We verify $(i) \Rightarrow (ii) \Rightarrow (v)$, $(i) \Rightarrow (iii) \Rightarrow (iv) \Rightarrow (v)$, and $(v) \Leftrightarrow (vi) \Rightarrow (i)$ (Figure~\ref{fig:kahler-cycle}(a)):
\begin{itemize}
\item \emph{$(i) \Rightarrow (ii)$ and $(i) \Rightarrow (iii) \Rightarrow (iv)$:} Every Oka manifold is Oka-$1$~\cite[Section~1]{AF25} and strongly dominable~\cite[Theorem~1.5]{ADGWX26a}, hence dominable by $\C^2$.
\item \emph{$(iv) \Rightarrow (v)$:} Holds in every dimension by Campana~\cite[Corollary~8.11]{Cam04}.
\item \emph{$(ii) \Rightarrow (v)$:} Assume $S$ is Oka-$1$, and let $\sigma : S \to S_0$ be a contraction to a minimal compact K\"ahler model $S_0$ (blowing down $(-1)$-curves preserves the K\"ahler property~\cite[Chapter~IV, Section~3]{BHPV04}).
\begin{itemize}
\item If $\kappa(S) = 2$, then $S$ is projective of general type~\cite[Chapter~VI, Section~1]{BHPV04}, contradicting Proposition~\ref{prop:gen-type}.
\item If $\kappa(S) = 1$ and the canonical elliptic fibration $\pi : S_0 \to C$ has $\chi_{\orb}(C, \Delta) < 0$, then $S$ is not Oka-$1$ by Lemma~\ref{lem:hyperbolic-elliptic}, contradiction.
\item If $\kappa(S) = -\infty$ and $S_0 \to C$ is ruled over a curve $C$ of genus $g(C) \ge 2$, choose $x \in S \setminus E_\sigma$ and a tangent vector $v \in T_x S$ not tangent to the fiber of $S \to S_0 \to C$; \cite[Definition~1.1]{AF25} gives an entire curve $f : \C \to S$ with $f(0) = x$ and $f'(0) = v$, whose projection $\C \to C$ is nonconstant, contradicting Liouville's theorem on the universal cover $\Ddisc$ of $C$.
\item In all remaining compact K\"ahler cases (rational, ruled over an elliptic curve, $\kappa = 0$, or $\kappa = 1$ with $\chi_{\orb} \ge 0$), $S$ is special by Campana~\cite[Corollary~3.32]{Cam04}.
\end{itemize}
\item \emph{$(v) \Leftrightarrow (vi)$ and $(v) \Rightarrow (i)$:} Since K\"ahlerianity, $\kappa$, $\pi_1$, Campana specialness~\cite[Section~3]{Cam04}, and the Oka property (Theorem~\ref{thm:2}(3)) are all bimeromorphic invariants of compact K\"ahler surfaces, pass to a minimal compact K\"ahler model $S_0$ (which has even $b_1$, excluding class~VII and Kodaira surfaces):
\begin{itemize}
\item For $\kappa(S_0) = 2$: none of $(v)$, $(vi)$, $(i)$ holds.
\item For $\kappa(S_0) = -\infty$: $S_0$ is either $\Ptwo$ (simply connected, special, and Oka) or a $\Pone$-bundle over a smooth curve $C$, where $\pi_1(S_0) \cong \pi_1(C)$ is virtually abelian if and only if $g(C) \le 1$, which is equivalent to specialness~\cite[Corollary~3.32]{Cam04} and to the Oka property (Theorem~\ref{thm:3}).
\item For $\kappa(S_0) = 0$: $S_0$ is a complex $2$-torus ($\pi_1 \cong \Z^4$), bielliptic (virtually $\Z^4$), K3 ($\pi_1 = \{1\}$), or Enriques ($\pi_1 \cong \Z/2\Z$); all satisfy $(v)$, $(vi)$, and $(i)$.
\item For $\kappa(S_0) = 1$: let $\pi : S_0 \to C$ be the canonical elliptic fibration with orbifold base $(C, \Delta)$. By Campana~\cite[Theorem~3.30(2)--(6), Corollary~3.31(3), and Lemma~3.33(1)--(4)]{Cam04} (published as Lemma~3.34; see also~\cite[Remark~2.2(8)]{CW15}), $S_0$ is special if and only if $\chi_{\orb}(C, \Delta) \ge 0$, which is equivalent to $\pi_1(S_0)$ being virtually abelian (verified directly in Appendix~\ref{app:monodromy}), and by Theorem~\ref{thm:3} also equivalent to $S_0$ being Oka.
\end{itemize}
\end{itemize}
This completes the proof of Part~(1).

\textbf{Part (2): Smooth diffeomorphism invariance and deformation invariance for compact K\"ahler surfaces.} Let $S_1$ and $S_2$ be diffeomorphic connected compact K\"ahler surfaces. Then $\pi_1(S_1) \cong \pi_1(S_2)$ as topological invariants, and $\kappa(S_1) = \kappa(S_2)$ by the smooth invariance of Kodaira dimension proved by Friedman and Qin~\cite[Corollary~0.3]{FQ95}. By Part~(1), $S_j$ is Oka if and only if $\kappa(S_j) \le 1$ and $\pi_1(S_j)$ is virtually abelian; hence $S_1$ is Oka if and only if $S_2$ is Oka (Figure~\ref{fig:kahler-cycle}(b)).

For any proper holomorphic submersion $\pi : \mathcal{X} \to B$ over a connected complex manifold $B$ whose fibers $X_b = \pi^{-1}(b)$ are connected compact K\"ahler surfaces, Ehresmann's fibration theorem implies that all fibers $X_b$ ($b \in B$) are diffeomorphic. Consequently, $X_{b_0}$ is Oka if and only if every fiber $X_b$ ($b \in B$) is Oka.
\end{proof}

\section{Discussion}\label{sec:discussion}

With the classification, finite-puncture stability, blow-up invariance, Oka-$1$ equivalence, and K\"ahler smooth/deformation invariance completely resolved for compact complex surfaces, three natural higher-dimensional and noncompact problems stand out:

\begin{openquestion}[Finite Point Blow-Ups and Bimeromorphic Invariance in Dimension $\ge 3$]\label{oq:blowup-3d}
Does deleting a finite subset $F \subset X$---or blowing up finitely many points---preserve the Oka property for every compact Oka complex manifold $X$ of dimension $n \ge 3$? While Du~\cite[Theorem~1.6]{Du26} constructs noncompact line blow-ups $\Bl_A \C^n$ ($n \ge 3$) that fail to be Oka, the compact point-blow-up and bimeromorphic invariance problem remains open in dimensions $n \ge 3$.
\end{openquestion}

\begin{openquestion}[Quasi-Projective Special Surfaces and $\C$-Connectedness]\label{oq:quasi-proj}
Theorem~\ref{thm:4}(1) resolves the smooth projective (and compact K\"ahler) surface case of the special branch of Campana--Winkelmann's Question~1.8~\cite{CW15}. Does the analogous equivalence extend to log-special quasi-projective surfaces $S \setminus D$ with normal-crossings boundary $D$, and how does the Oka property interact with the $\C$-connectedness branch of~\cite[Definition~1.3]{CW15} in dimension two and higher?
\end{openquestion}

\begin{openquestion}[Smooth and Deformation Invariance for Compact K\"ahler Manifolds of Dimension $\ge 3$]\label{oq:deform-3d}
In dimension two, Theorem~\ref{thm:4}(2) settles Conjecture~10.3 of~\cite{ADGWX26a} via the six-way equivalence with $(\kappa \le 1,\ \pi_1\text{ virtually abelian})$ and Friedman--Qin's smooth invariance of Kodaira dimension~\cite{FQ95}. Does the Oka property remain invariant under smooth proper K\"ahler deformations (or diffeomorphisms) in complex dimensions $n \ge 3$, where specialness is no longer determined solely by $\kappa$ and $\pi_1$?
\end{openquestion}

\appendix

\section{Self-Contained Cohomological and Monodromy Proofs}\label{app:cohom}

For completeness and self-containment, we record direct proofs of the global section existence used in Theorem~\ref{thm:1} and the characterization of virtual abelianness of $\pi_1(S_0)$ for minimal properly elliptic surfaces used in Theorem~\ref{thm:4}(1).

\subsection{Direct sheaf-cohomological proof of global sections over \texorpdfstring{$\C$}{C}}\label{app:sections}

To complement~\cite[Lemma~4.4]{BL00b}, we verify directly that any relatively minimal elliptic fibration $\widetilde{\pi} : \widetilde{S}^* \to \C$ without multiple fibers admits a global holomorphic section into its smooth locus $\widetilde{U} \subset \widetilde{S}^*$ (formed by choosing one multiplicity-$1$ component in each fiber and deleting all singular points).

Let $\Sigma \subset \C$ be the closed discrete set of critical values of $\widetilde{\pi}$, and let $\mathcal{G}^0 \to \C$ be the smooth identity-component relative complex Lie group of $\Jac(\widetilde{\pi}) \to \C$. By Kodaira's local classification of non-multiple fibers~\cite[Chapter~V, Section~9]{BHPV04}, every point of $\C$ admits an open disc neighborhood $U_\alpha$ over which $\widetilde{U}$ has a local holomorphic section $\sigma_\alpha : U_\alpha \to \widetilde{U}$ and hence a canonical relative Abel identification $\psi_\alpha : \mathcal{G}^0|_{U_\alpha} \xrightarrow{\sim} \widetilde{U}|_{U_\alpha}$ sending the zero section to $\sigma_\alpha$. On each overlap $U_{\alpha\beta}$, changing the origin on smooth fibers acts by translation by the difference of the two sections; thus the transition map $\psi_\beta^{-1} \circ \psi_\alpha$ agrees on the dense open smooth-fiber locus with fiberwise translation by the holomorphic section $(\psi_\beta^{-1} \circ \psi_\alpha)(0) \in \Oc(\mathcal{G}^0)(U_{\alpha\beta})$, and hence equals that translation everywhere on $\mathcal{G}^0|_{U_{\alpha\beta}}$ by holomorphicity. Therefore $\widetilde{U}$ is a genuine $\Oc(\mathcal{G}^0)$-torsor classified in $H^1(\C, \Oc(\mathcal{G}^0))$.

In Kodaira's fiberwise exponential exact sequence
\[
0 \longrightarrow \mathcal{L} \longrightarrow \Oc_{\C}(\Lie \mathcal{G}^0) \longrightarrow \Oc(\mathcal{G}^0) \longrightarrow 0,
\]
the line bundle $\Lie \mathcal{G}^0$ over the contractible Stein manifold $\C$ is trivial and $H^1(\C, \Oc_{\C}) = 0$ by Cartan's Theorem~B, so $H^1(\C, \Oc(\mathcal{G}^0)) \hookrightarrow H^2(\C, \mathcal{L})$. Letting $j : V := \C \setminus \Sigma \hookrightarrow \C$ and $i : \Sigma \hookrightarrow \C$ be the inclusions and $\Lambda := \mathcal{L}|_V$ the rank-$2$ period local system, the injection $j_! \Lambda \hookrightarrow \mathcal{L}$ has cokernel supported on the discrete set $\Sigma$, so $H^2(\C, \mathcal{L}) \cong H^2(\C, j_! \Lambda)$. Choose pairwise disjoint open discs $D_a \subset \C$ around $a \in \Sigma$ with pairwise disjoint closures and set $D_a^* := D_a \setminus \{a\}$. In the exact triangle $j_! \Lambda \to Rj_* \Lambda \to i_* i^* Rj_* \Lambda$, the morphism $Rj_* \Lambda \to i_* i^* Rj_* \Lambda$ induces an isomorphism on hypercohomology over each open disc $D_a$ by radial homotopy of $D_a^*$ to arbitrarily small punctured discs around $a$, so $H^q(D_a, j_! \Lambda) = 0$ for all $q \ge 0$. On $V$, $H^2(V, \Lambda) = 0$ because $V$ has the homotopy type of a one-dimensional CW complex, and exhausting $\C$ by concentric discs shows that $\pi_1(V)$ is freely generated by based meridians $\gamma_a$ ($a \in \Sigma$), so arbitrary cocycle values on the generators yield surjectivity of $H^1(V, \Lambda) \to \prod_{a \in \Sigma} H^1(D_a^*, \Lambda)$. Mayer--Vietoris for the open cover $\C = V \cup \bigsqcup_{a \in \Sigma} D_a$ then gives $H^2(\C, j_! \Lambda) = 0$, whence $H^1(\C, \Oc(\mathcal{G}^0)) = 0$ and $\widetilde{U}$ admits a global holomorphic section $\sigma : \C \to \widetilde{U}$.

\subsection{Self-contained monodromy proof of virtual abelianness of \texorpdfstring{$\pi_1(S_0)$}{pi\_1(S\_0)} for \texorpdfstring{$\kappa = 1$}{kappa = 1}}\label{app:monodromy}

Let $\pi : S_0 \to C$ be the canonical elliptic fibration of a minimal compact K\"ahler surface $S_0$ with $\kappa(S_0) = 1$ and orbifold base $(C, \Delta)$.

First recall the orbifold fundamental-group exact sequence for any minimal elliptic surface $\pi' : S_0' \to C'$ with singular or multiple locus $\Sigma \subset C'$: deleting $\Sigma$ and its fibers leaves a smooth proper torus bundle with exact homotopy sequence $\pi_1(F) \to \pi_1(S_0' \setminus \pi'^{-1}(\Sigma)) \to \pi_1(C' \setminus \Sigma) \to 1$. Restoring the deleted fibers quotients $\pi_1(S_0' \setminus \pi'^{-1}(\Sigma))$ by the normal closure of small meridians around the smooth loci of the fiber irreducible components (by transversality away from the finitely many singular points). Modulo the image of $\pi_1(F)$, a meridian around a component of multiplicity $a$ over $p \in \Sigma$ maps to a conjugate of the $a$-th power of the base meridian $\gamma_p \in \pi_1(C' \setminus \Sigma)$, so the induced quotient of $\pi_1(C' \setminus \Sigma)$ is precisely $\pi_1^{\orb}(C', \Delta')$ (with the gcd multiplicities $m_p'$) and we obtain the exact sequence
\[
\pi_1(F) \longrightarrow \pi_1(S_0') \longrightarrow \pi_1^{\orb}(C', \Delta') \longrightarrow 1.
\]

If $\chi_{\orb}(C, \Delta) < 0$, Lemma~\ref{lem:hyperbolic-elliptic} gives a finite unramified cover $S_0' \to S_0$ surjecting onto a curve $C'$ of genus $g(C') \ge 2$ with connected fibers, so $\pi_1(S_0')$ surjects onto $\pi_1(C')$ (which contains a non-abelian free group), hence $\pi_1(S_0)$ is not virtually abelian.

Conversely, if $\chi_{\orb}(C, \Delta) \ge 0$, there is a finite unramified cover $S_0' \to S_0$ whose elliptic fibration $\pi' : S_0' \to C'$ has either (a)~$C' \cong \Pone$ with at most two multiple fibers of coprime multiplicities $(m_1', m_2')$, or (b)~$C'$ an elliptic curve with no multiple fibers. (Indeed, good nonhyperbolic orbifolds reduce via Lemma~\ref{lem:orbifold-base-change} to $C' = \Pone$ or $E$ with no multiple fibers; for a bad spindle $(\Pone; m_1, m_2)$ with $d := \gcd(m_1, m_2) > 1$, pulling back along the degree-$d$ cyclic branched cover $t = w^d$ ramified at the two multiple points $\{0, \infty\}$ gives local fiber product equations $w^d - u(x, y) g(x, y)^{m_i} = \prod_{j=0}^{d-1}(w - \zeta_d^j v(x, y) g(x, y)^{m_i/d}) = 0$, whose normalization separates the $d$ smooth branches into a finite unramified cover $S_0' \to S_0$ with residual coprime multiplicities $m_1' = m_1/d$ and $m_2' = m_2/d$.)

In Case~(a), $\pi_1^{\orb}(\Pone; m_1', m_2') = \{1\}$ since $\gcd(m_1', m_2') = 1$, so the exact sequence above displays $\pi_1(S_0')$ as a quotient of $\pi_1(F) \cong \Z^2$, hence abelian.

In Case~(b), $\pi_1^{\orb}(C', 0) = \pi_1(C') \cong \Z^2$, and since $\kappa(S_0') = 1$, $S_0'$ cannot be a smooth elliptic bundle over $C'$ (which would have $c_2 = 0$, $\chi(\Oc) = 0$, and $\kappa \le 0$~\cite[Chapter~V, Section~5]{BHPV04}), so $\pi'$ has a nonempty finite set $\Sigma \subset C'$ of singular fibers (none multiple) and $c_2(S_0') = 12\chi(\Oc_{S_0'}) > 0$. If any singular fiber is additive ($II, III, IV, I_b^*, II^*, III^*, IV^*$), it is simply connected and a small regular neighborhood of it retracts onto it while containing nearby smooth fibers by properness, so $\pi_1(F) \to \pi_1(S_0')$ is trivial and $\pi_1(S_0') \cong \pi_1(C') \cong \Z^2$. Otherwise every singular fiber over $p_i \in \Sigma$ has type $I_{b_i}$ ($b_i \ge 1$) with $\sum_i b_i = c_2(S_0') > 0$. Each $I_{b_i}$ fiber kills a primitive vanishing cycle $v_i \in H_1(F, \Z) \cong \Z^2$ inside $\pi_1(S_0')$ and has monodromy $T_i(w) = w + b_i \langle w, v_i \rangle v_i$ ($b_i > 0$). By conjugation in $\pi_1(S_0')$, every monodromy translate $\rho(\gamma)(v_i)$ ($\gamma \in \pi_1(C' \setminus \Sigma)$) also vanishes in $\pi_1(S_0')$. These translates cannot all lie in a single rank-$1$ subgroup $\Z v_0 \subset \Z^2$: otherwise $\rho(\pi_1(C' \setminus \Sigma)) \subset \SL_2(\Z)$ would stabilize $\Z v_0$, hence lie in the abelian subgroup $\{\pm \bigl(\begin{smallmatrix} 1 & n \\ 0 & 1 \end{smallmatrix}\bigr)\}$, so the punctured-torus relation $[\alpha, \beta] \prod_i \gamma_i = 1$ in $\pi_1(C' \setminus \Sigma)$ would force $\bigl(\begin{smallmatrix} 1 & \sum b_i \\ 0 & 1 \end{smallmatrix}\bigr) = \prod_i T_i = [\rho(\alpha), \rho(\beta)]^{-1} = I_2$, contradicting $\sum b_i > 0$. Thus the killed translates generate a finite-index subgroup of $\pi_1(F) \cong \Z^2$, so $K := \ker(\pi'_* : \pi_1(S_0') \twoheadrightarrow \pi_1(C') \cong \Z^2) = \im(\pi_1(F) \to \pi_1(S_0'))$ is finite abelian. Passing to the finite-index subgroup $A \le \Z^2$ acting trivially on $K$ by conjugation yields a finite-index central extension $1 \to K \to \Gamma_1 \to A \to 1$. Choose lifts $\tilde{x}, \tilde{y} \in \Gamma_1$ of a $\Z$-basis of $A \cong \Z^2$ and put $m := |K|$; since $[\tilde{x}, \tilde{y}] \in K$ is central of order dividing $m$, we have $[\tilde{x}^m, \tilde{y}^m] = [\tilde{x}, \tilde{y}]^{m^2} = 1$, so the subgroup $\langle \tilde{x}^m, \tilde{y}^m, K \rangle \le \Gamma_1$ (the preimage of $m A$) is a finite-index abelian subgroup of $\pi_1(S_0')$. Therefore $\pi_1(S_0)$ is virtually abelian.

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\begingroup\raggedright

\endgroup

\end{document}